\pdfoutput=1
\documentclass[preprint,11pt,number,sort&compress]{elsarticle}

\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{placeins}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,shapes.geometric,fit,calc,decorations.pathreplacing}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=green!45!black,urlcolor=blue!60!black]{hyperref}

\journal{Finite Fields and Their Applications}

\makeatletter
\def\ps@pprintTitle{%
	\let\@oddhead\@empty
	\let\@evenhead\@empty
	\def\@oddfoot{\reset@font\hfil\thepage\hfil}%
	\let\@evenfoot\@oddfoot
}
\makeatother

\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\F}{\mathbb{F}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\tmin}{t_{\min}}
\newcommand{\rev}[1]{\operatorname{rev}(#1)}
\newcommand{\trunc}[2]{\operatorname{trunc}_{#2}(#1)}
\newcommand{\stripX}{\operatorname{strip}_x}
\newcommand{\padOdd}{\operatorname{padOdd}}
\newcommand{\submask}{\preceq}
\newcommand{\bitand}{\mathbin{\&}}

\DeclareRobustCommand{\lean}[1]{{\normalfont\ttfamily\footnotesize\def\_{\textunderscore\penalty50\hskip0pt}#1}}
\DeclareRobustCommand{\Ftwox}{\texorpdfstring{$\F_2[x]$}{F2[x]}}
\begin{document}

\begin{frontmatter}

\title{Exact Stopping Times and Super-Linear Lower Bounds for the Polynomial Collatz Map over \Ftwox}

\author[inst1]{Guanjie Gao\corref{cor1}}
\cortext[cor1]{Corresponding author. ORCID: \href{https://orcid.org/0009-0001-7122-2466}{0009-0001-7122-2466}.}
\ead{gaoguanjienku@mail.nankai.edu.cn}
\affiliation[inst1]{organization={School of Mathematical Sciences, Nankai University},
                    city={Tianjin},
                    postcode={300071},
                    country={China}}

\begin{abstract}
Let $T$, $T_1$, and $S_3$ denote the standard polynomial Collatz map, its shortcut variant, and the reversal-dual map on $\F_2[x]$.
Denoting the minimum $F$-stopping time of $f$ to~$1$ by $\tmin(f, F)$, let $\sigma(d) := \max\{\tmin(f, T) : f \in \F_2[x] \setminus \{0\},\; \deg f = d\}$ be the maximal $T$-stopping time at degree $d$.
We determine the exact $S_3$-stopping times of the geometric orbit family $Q(n, 2^k - 2^{k-\ell}) = \sum_{s=0}^{2^k - 2^{k-\ell}} x^{s(2^n + 1)}$ ($1 \le \ell \le k \le n$), proving $\tmin\bigl(Q(n, 2^k - 2^{k-\ell}),\, S_3\bigr) = 2^n\bigl((k + \ell - 3)\cdot 2^k + 4\bigr)$.
For $P_n = Q(n, 2^n - 1)$ ($n \ge 1$), this yields $\tmin(P_n, T_1) = (2n - 2)4^n + 4\cdot 2^n - 1$, $\tmin(P_n, T) = (4n - 5)4^n + 8\cdot 2^n - 1$, and $\hat{\tau}(P_n) := \tmin(P_n, \hat{T}) = (2n - 2)4^n + 4\cdot 2^n - 2 \sim 2n\cdot 4^n$ under Inselmann's conjugated map $\hat{T}$.
Truncation cannot increase the $S_3$-stopping time of an odd polynomial.
For each $d \ge 15$, with $n = \lfloor \log_4(d + 1) \rfloor$, we use this fact and reversal to construct from $P_n$ or $R_n = Q(n + 1, 2^n - 1)$ an odd polynomial $f$ of degree $d$ with $\tmin(f, T) \ge (2n - 2)d$ and $2\,\tmin(f, T_1) \ge (2n - 1)d$, giving $\tmin(f, T) \ge d\ln d$ for $d \ge 4095$ and $2\,\tmin(f, T_1) \ge d\ln d$ for $d \ge 255$.
Refining $[4^n - 1, 4^{n+1} - 1)$ by four intermediate orbit anchors yields, for every $d \ge 65535 = 4^8 - 1$, an odd degree-$d$ polynomial $f$ with $\tmin(f, T) \ge d(\lfloor \log_2 d \rfloor + 1) > d\log_2 d$, proving $\sigma(d) = \Omega(d\log d)$ and $\sigma(d) > d\log_b d$ for all such $d$ and every base $b \ge 2$.
The exact identities for $S_3$ on this family, the formulas for $P_n$ and $R_n$ under $T_1$ and $T$, the formula for $\hat{\tau}(P_n)$, and the finite-degree bounds are verified in Lean~4 with Mathlib.
\end{abstract}

\begin{keyword}
Polynomial Collatz map \sep
Stopping time \sep
Finite fields \sep
Lucas's theorem \sep
Super-linear lower bound \sep
Lean~4 formalization
\MSC[2020] 11T06 \sep 37P05 \sep 37P25 \sep 11B83 \sep 68V20
\end{keyword}

\end{frontmatter}

\section{Introduction and Main Results}
\label{sec:intro}

\subsection{Background and motivation}

The classical Collatz ($3n+1$) problem asks whether every positive integer eventually reaches $1$ under the map $n \mapsto n/2$ ($n$ even) and $n \mapsto 3n+1$ ($n$ odd).
In 2008, Hicks, Mullen, Yucas, and Zavislak~\cite{HMYZ2008} studied a natural polynomial analogue over the ring $\F_2[x]$ by replacing the integer prime $2$ with the irreducible polynomial $x$ and the multiplier $3$ with $x+1$.

\begin{definition}[Polynomial Collatz maps; \lean{T}, \lean{T1}, \lean{T3}, \lean{S3}]
\label{def:maps}
For $f \in \F_2[x]$, define the \emph{standard polynomial Collatz map} $T\colon \F_2[x] \to \F_2[x]$ and the \emph{shortcut map} $T_1\colon \F_2[x] \to \F_2[x]$ by
\[
  T(f) = \begin{cases}
    f/x & \text{if } f(0) = 0,\\
    (x+1)f + 1 & \text{if } f(0) = 1,
  \end{cases}
  \qquad
  T_1(f) = \begin{cases}
    f/x & \text{if } f(0) = 0,\\
    \dfrac{(x+1)f + 1}{x} & \text{if } f(0) = 1.
  \end{cases}
\]
We say that $f \in \F_2[x]$ is \emph{odd} if $f(0) = 1$ (equivalently, $x \nmid f$), and \emph{even} if $f(0)=0$.
Unless specified otherwise, all iteration counts, indices and exponents of polynomials are nonnegative integers. We use ordinary integer differences in formulas for degrees and times and take empty sums to be zero. Throughout, $\N = \{0, 1, 2, \dots\}$ denotes the set of nonnegative integers, and for $a, b \in \Z$ we write $[a, b] := \{m \in \Z : a \le m \le b\}$ (and similarly $(a, b)$, $(a, b]$, $[a, b)$) for integer intervals. For $f = \sum_{r} f_r x^r \in \F_2[x]$, we write $[x^r]f := f_r \in \F_2$ for the coefficient of $x^r$ and adopt the convention $\deg 0 = 0$ (matching Mathlib4's \lean{Polynomial.natDegree}).
For any nonzero $f \in \F_2[x]$, let $v_x(f) := \max\{v \in \N : x^v \mid f\}$ denote its $x$-adic valuation, and set $\stripX(f) := f / x^{v_x(f)}$ (\lean{stripX}), with $\stripX(0) = 0$.
The \emph{accelerated odd Collatz map} $T_3$ (\lean{T3}) and the \emph{dual leading-term annihilation map} $S_3$ (\lean{S3}) are defined by
\[
  T_3(f) = \stripX\bigl((x+1)f + 1\bigr),
  \qquad
  S_3(g) = \begin{cases}
    (x+1)g + x^{\deg g + 1} & \text{if } g \neq 0,\\
    0 & \text{if } g = 0.
  \end{cases}
\]
For any self-map $F$ write $F^{[t]}$ for its $t$-fold iterate (the identity for $t=0$). For $F\colon \F_2[x]\to\F_2[x]$, we say that $f \in \F_2[x]$ \emph{terminates} under $F$ (\lean{Terminates}) if there exists $t \in \N$ such that $F^{[t]}(f) = 1$, in which case its \emph{minimum stopping time} (\lean{stopTime}) is
\[
  \tmin(f, F) := \min\bigl\{\, t \in \N : F^{[t]}(f) = 1 \,\bigr\}.
\]
\end{definition}

We use the notation $T,T_3,S_3$ of Alon, Behajaina, and Paran~\cite[Definitions~2.1 and~2.3]{ABP2024}. Their $T_1(f)$ is $(x+1)f+1$. Our shortcut $T_1$ follows Inselmann~\cite{Inselmann2024}, who writes $T_0$ for our $T$ and $T$ for the conjugate of $T_1$ by $f(x)\mapsto f(x+1)$. Numbered references to~\cite{ABP2024} and~\cite{Inselmann2024} use the indicated arXiv versions.
Our count starts at $t=0$, as in Section~2 of~\cite{ABP2024}. The positive-time convention in its introduction differs for the starting value $1$ only.

Hicks et al.~\cite{HMYZ2008} proved that every nonzero $f \in \F_2[x]$ terminates under $T$ with quadratic upper bound $\tmin(f, T) = O((\deg f)^2)$ (see also the introductions to~\cite{ABP2024,Inselmann2024}).
For each prime $p$, Behajaina and Paran~\cite{BP2023} proved a quadratic bound on the time to periodicity in $\F_p[x]$ and classified the cycles. For $\F_p[[x]]$ they characterized the eventually periodic series, which form only a countable set.
Over $\F_2[x]$, Alon, Behajaina, and Paran~\cite[Theorem~1.1]{ABP2024} used the reversal-dual map $S_3$ to prove
\[
  \sigma(d) := \max\bigl\{\,\tmin(f, T) : f \in \F_2[x] \setminus \{0\},\; \deg f = d\,\bigr\} = O(d^{1.5}).
\]
They asked in~\cite[Question~4.1]{ABP2024} for the true asymptotic growth of $\sigma(d)$, contrasting it with their Conjecture~4.2 that the \emph{average} stopping time over nonzero degree-$d$ polynomials, $\rho(d) := 2^{-d}\sum_{f \in \F_2[x] \setminus \{0\},\, \deg f = d} \tmin(f, T)$, is linear in~$d$.
In particular, they noted in~\cite[Section~4]{ABP2024} that computer experiments by Alon Rosenperl suggest that $\sigma(d)$ is \emph{not} linear in $d$, and specifically that
\[
  \sigma(d) \ge d \cdot \log(d) \qquad \text{for all sufficiently large } d
\]
(no base is specified in~\cite{ABP2024}). The authors reported that they had no proof of this observation.
Inselmann~\cite[Theorems~1.1 and~3.5]{Inselmann2024} proved that the mean shortcut time $\rho_1(d)$ over the $2^d$ nonzero polynomials of degree $d$ satisfies $\rho_1(d)/d\to 2$, and gave another proof of the bound $\tmin(f,T_1)=O((\deg f)^{1.5})$. Both results transfer from his conjugate map because substitution of $x+1$ for $x$ permutes each degree class and fixes $1$. As noted in~\cite[Section~1]{Inselmann2024}, $2\,\tmin(f,T_1)=\tmin(f,T)+\deg f$ for nonzero $f$ (proved again in Proposition~\ref{prop:duality}(iv)). Hence $\rho(d)=2\rho_1(d)-d$, so $\rho(d)/d\to 3$, confirming Conjecture~4.2 of~\cite{ABP2024}.
Moreover, in the August~2025 revision~\cite[v2, Remark~3.8]{Inselmann2024}, Inselmann introduced the polynomials
\[
  P_n(x) := \sum_{k=0}^{2^n - 1} x^{4^n - k(2^n + 1) - 1} = \sum_{s=0}^{2^n - 1} x^{s(2^n + 1)} \in \F_2[x]
\]
of degree $4^n - 1$, observing numerically for small $n$ that a conjugated variant $\hat{T}$ of $T_1$ appeared to have stopping time $\hat{\tau}(P_n) := \tmin(P_n, \hat{T}) \approx n \cdot 4^n$, without proof.

\subsection{Main results}

Our exact orbit formulas concern the subfamily $m=2^k-2^{k-\ell}$, $1\le\ell\le k\le n$, of the polynomials $Q(n,m)$ defined below. It contains $P_n$ for $n\ge1$. We use its orbits to prove $\sigma(d)>d\log_2d$ for every $d\ge65535$. This gives a lower bound in Question~4.1 of~\cite{ABP2024} and leaves a gap to the $O(d^{1.5})$ upper bound.

\begin{definition}[Geometric polynomial family; \lean{polyQ}, \lean{polyP}, \lean{polyR}]
\label{def:polyQ}
For $n, m \in \N$, define
\[
  Q(n, m) := \sum_{s=0}^{m} x^{s(2^n + 1)} \in \F_2[x],
  \qquad
  P_n := Q(n,\, 2^n - 1),
  \qquad
  R_n := Q(n + 1,\, 2^n - 1).
\]
Then $Q(n, m)$ is odd of degree $m(2^n + 1)$ and self-reciprocal, meaning $\rev{Q(n,m)} = Q(n,m)$ where $\rev{f}(x) := x^{\deg f} f(x^{-1})$ (for $f \neq 0$, with $\rev{0} := 0$) denotes the reciprocal (reversal) polynomial (Section~\ref{sec:trunc}; denoted $\widehat{f}$ in~\cite{ABP2024}, written $\rev{f}$ here to avoid collision with Inselmann's operator $\hat{T}$): indeed, substituting $s' = m - s$ gives $x^{m(2^n+1)} \sum_{s=0}^m x^{-s(2^n+1)} = \sum_{s'=0}^m x^{s'(2^n+1)} = Q(n, m)$.
In particular, $\deg P_n = 4^n - 1$ and $\deg R_n = (2^n - 1)(2^{n+1} + 1) = 2\cdot 4^n - 2^n - 1$.
\end{definition}

\begin{maintheorem}[Exact stopping times]
\label{thm:exact}
For all integers $1 \le \ell \le k \le n$, put $g=Q(n,2^k-2^{k-\ell})$ and $D=\deg g$. Then $g$ terminates under $S_3,T_3,T_1,T$, with
\begin{equation}
\label{eq:exact-Q-orbit}
  \tmin\bigl(Q(n, 2^k - 2^{k-\ell}),\, S_3\bigr) = 2^n\bigl((k + \ell - 3)\cdot 2^k + 4\bigr).
\end{equation}
Writing $s$ for the value in~\eqref{eq:exact-Q-orbit}, we have
\[
  \tmin(g,T_3)=s,\qquad \tmin(g,T_1)=s+D,\qquad \tmin(g,T)=2s+D.
\]
In particular, setting $\ell = k$ gives, for all integers $1 \le k \le n$,
\begin{equation}
\label{eq:exact-Q}
  \tmin\bigl(Q(n, 2^k - 1),\, S_3\bigr) = 2^n\bigl((2k - 3)\cdot 2^k + 4\bigr).
\end{equation}
Consequently, for every integer $n \ge 1$, the polynomials $P_n$ and $R_n$ terminate under $S_3$, $T_1$, and $T$, with exact stopping times
\begin{align}
  \tmin(P_n, S_3) &= (2n - 3)\,4^n + 4\cdot 2^n,
  & \tmin(R_n, S_3) &= (4n - 6)\,4^n + 8\cdot 2^n, \label{eq:exact-S3}\\
  \tmin(P_n, T_1) &= (2n - 2)\,4^n + 4\cdot 2^n - 1,
  & \tmin(R_n, T_1) &= (4n - 4)\,4^n + 7\cdot 2^n - 1, \label{eq:exact-T1}\\
  \tmin(P_n, T) &= (4n - 5)\,4^n + 8\cdot 2^n - 1,
  & \tmin(R_n, T) &= (8n - 10)\,4^n + 15\cdot 2^n - 1. \label{eq:exact-T}
\end{align}
\end{maintheorem}

Since $\deg P_n/4^n\to1$ and $\log_2(\deg P_n)=2n+\log_2(1-4^{-n})$, Theorem~\ref{thm:exact} yields
\begin{align*}
  \lim_{n \to \infty} \frac{\tmin(P_n, T_1)}{\deg(P_n)\log_2 \deg(P_n)} &= 1,
  \qquad
  \lim_{n \to \infty} \frac{\tmin(P_n, T)}{\deg(P_n)\log_2 \deg(P_n)} = 2,\\
  \lim_{n \to \infty} \frac{\tmin(P_n, T)}{\deg(P_n)\ln\deg(P_n)} &= \frac{2}{\ln 2} \approx 2.885.
\end{align*}
This also determines the exact stopping time $\hat{\tau}(P_n) := \tmin(P_n, \hat{T})$ under the conjugated operator $\hat{T}$ of~\cite[v2, Remark~3.8]{Inselmann2024}.
Recall from~\cite[Section~2]{Inselmann2024} the formal Laurent-series operator $\mathcal{P}(r) := \frac{x}{x+1}r = \sum_{m=0}^\infty x^{-m} r$ on $\F_2((x^{-1}))$ (denoted $P$ in~\cite{Inselmann2024}) and the polynomial-part projection $[\,\cdot\,]_{\ge 0}\colon \F_2((x^{-1})) \to \F_2[x]$ (denoted $[\,\cdot\,]$ in~\cite{Inselmann2024}, dropping all terms of negative degree).
Composing the restrictions of $\mathcal{P}$ and $\mathcal{P}^{-1}(r) = \frac{x+1}{x}r$ to $\F_2[x]$ with $[\,\cdot\,]_{\ge 0}$ via~\cite[Lemma~2.1(1),(5)]{Inselmann2024} defines the polynomial maps $\Phi, \Phi^{-1}\colon \F_2[x] \to \F_2[x]$ (\lean{Phi}, \lean{PhiInv}; writing $\Phi^{-1}$ in anticipation of Proposition~\ref{prop:That}(i)) by
\[
  \Phi(g) := [\mathcal{P}(g)]_{\ge 0} = \sum_{k=0}^{\deg g}\Biggl(\sum_{j=k}^{\deg g} g_j\Biggr) x^k,
  \qquad
  \Phi^{-1}(f) := [\mathcal{P}^{-1}(f)]_{\ge 0} = f + \frac{f + f(0)}{x}
\]
for $g = \sum_j g_j x^j$ and $f = \sum_j f_j x^j$ in $\F_2[x]$, so that $[x^k]\Phi^{-1}(f) = f_k + f_{k+1}$ for every $k \in \N$ (in particular, $\Phi^{-1}(f)(0) = f_0 + f_1$).

\begin{proposition}[Conjugated operator $\hat{T}$ and exact formula for $\hat{\tau}(P_n)$; \lean{PhiInv\_Phi}, \lean{Phi\_PhiInv}, \lean{That}, \lean{That\_eq\_piecewise}, \lean{PhiInv\_eq\_T1\_of\_odd}, \lean{stopTime\_That\_eq\_stopTime\_T1\_sub\_one}, \lean{stopTime\_That\_polyP}]
\label{prop:That}
Let $\hat{T} := \Phi \circ T_1 \circ \Phi^{-1} \colon \F_2[x] \to \F_2[x]$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item The maps $\Phi$ and $\Phi^{-1}$ are mutual inverse bijections on $\F_2[x]$ fixing~$1$.
  \item For every $f = \sum_j f_j x^j \in \F_2[x]$, $\hat{T}(f)$ agrees with the piecewise formula of~\cite[v2, Remark~3.8]{Inselmann2024}:
  \begin{equation}
  \label{eq:That-piecewise}
    \hat{T}(f) = \begin{cases}
      \dfrac{f + f(0)}{x} & \text{if } \Phi^{-1}(f)(0) = f_0 + f_1 = 0,\\[8pt]
      \dfrac{(x+1)f + f(0)}{x} & \text{if } \Phi^{-1}(f)(0) = f_0 + f_1 = 1.
    \end{cases}
  \end{equation}
  \item For every odd polynomial $f \in \F_2[x]$ with $f \neq 1$, $f$ terminates under $\hat{T}$ and $\hat{\tau}(f) := \tmin(f, \hat{T}) = \tmin(f, T_1) - 1$ \textup{(}whereas $\hat{\tau}(1) = \tmin(1, T_1) = 0$\textup{)}.
  In particular, for every integer $n \ge 1$,
  \[
    \hat{\tau}(P_n) = \tmin(P_n, T_1) - 1 = (2n - 2)\,4^n + 4\cdot 2^n - 2 \sim 2n\cdot 4^n.
  \]
\end{enumerate}
\end{proposition}

We prove Proposition~\ref{prop:That} after Theorem~\ref{thm:exact} in Section~\ref{sec:exact-lower}.
In particular $\hat{\tau}(P_n)/(n4^n)\to2$, equivalently $\hat{\tau}(P_n)\sim\deg(P_n)\log_2\deg(P_n)$. This determines the leading constant in the growth suggested by the small-$n$ computations of~\cite[v2, Remark~3.8]{Inselmann2024}.
Table~\ref{tab:values} illustrates the exact values of Theorem~\ref{thm:exact} and Proposition~\ref{prop:That} for $1 \le n \le 6$.

\begin{table}[ht]
\centering
\caption{Exact stopping times of $P_n = Q(n, 2^n-1)$ and $R_n = Q(n+1, 2^n-1)$ for $1 \le n \le 6$ (with $d = \deg P_n$ and $d = \deg R_n$ in the left and right panels, respectively).}
\label{tab:values}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}crrrrrrcrrrrr@{}}
\toprule
& \multicolumn{6}{c}{$P_n = Q(n, 2^n - 1)$} & & \multicolumn{5}{c}{$R_n = Q(n+1, 2^n - 1)$} \\
\cmidrule(lr){2-7} \cmidrule(lr){9-13}
$n$ & $\deg P_n$ & $S_3$ & $T_1$ & $\hat{\tau}(P_n)$ & $T$ & $\frac{\tmin(P_n, T)}{d\ln d}$ & & $\deg R_n$ & $S_3$ & $T_1$ & $T$ & $\frac{\tmin(R_n, T)}{d\ln d}$ \\
\midrule
1 & $3$ & $4$ & $7$ & $6$ & $11$ & $3.338$ & & $5$ & $8$ & $13$ & $21$ & $2.610$ \\
2 & $15$ & $32$ & $47$ & $46$ & $79$ & $1.945$ & & $27$ & $64$ & $91$ & $155$ & $1.742$ \\
3 & $63$ & $224$ & $287$ & $286$ & $511$ & $1.958$ & & $119$ & $448$ & $567$ & $1015$ & $1.785$ \\
4 & $255$ & $1344$ & $1599$ & $1598$ & $2943$ & $2.083$ & & $495$ & $2688$ & $3183$ & $5871$ & $1.912$ \\
5 & $1023$ & $7296$ & $8319$ & $8318$ & $15615$ & $2.202$ & & $2015$ & $14592$ & $16607$ & $31199$ & $2.035$ \\
6 & $4095$ & $37120$ & $41215$ & $41214$ & $78335$ & $2.300$ & & $8127$ & $74240$ & $82367$ & $156607$ & $2.140$ \\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier
We next pass from the sparse degrees of $P_n$ and $R_n$ to all degrees $d\ge15$. The construction in Section~\ref{sec:exact-lower} uses monotonicity of the $S_3$-stopping time under truncation of odd polynomials, followed by reversal.

\needspace{10\baselineskip}
\begin{maintheorem}[All-degree lower bounds]
\label{thm:lower}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \textup{(Two-anchor discrete bound, all $d \ge 15$)} For every integer $d \ge 15$, writing $n := \lfloor \log_4(d + 1) \rfloor \ge 2$, there exists an odd polynomial $f \in \F_2[x]$ of exact degree $d$ that terminates under $T$ and $T_1$ and satisfies
  \[
    \tmin(f, T) \ge (2n - 2)\,d \ge d\bigl(\lfloor \log_2 d \rfloor - 3\bigr),
    \qquad
    2\,\tmin(f, T_1) \ge (2n - 1)\,d \ge d\bigl(\lfloor \log_2 d \rfloor - 2\bigr).
  \]
  \item \textup{(Natural-logarithm thresholds)} For every integer $d \ge 4095$, there exists an odd polynomial $f \in \F_2[x]$ of exact degree $d$ terminating under $T$ with $\tmin(f, T) \ge d \ln d$; and for every integer $d \ge 255$, there exists an odd polynomial $f \in \F_2[x]$ of exact degree $d$ terminating under $T_1$ with $2\,\tmin(f, T_1) \ge d \ln d$.
  \item \textup{(Rosenperl's empirical bound in base~$2$, and every base $b \ge 2$)} For every integer $d \ge 65535 = 4^8 - 1$, there exists an odd polynomial $f \in \F_2[x]$ of exact degree $d$ terminating under $T$ and $T_1$ such that
  \[
    \tmin(f, T) \ge d\bigl(\lfloor \log_2 d \rfloor + 1\bigr) > d\log_2 d,
  \]
  and consequently $\tmin(f, T) > d\log_b d$ for every real base $b \ge 2$.
\end{enumerate}
In particular, letting $\sigma_{\mathrm{odd}}(d) := \max\{\tmin(f, T) : f \in \F_2[x] \text{ odd},\, \deg f = d\}$, part~\textup{(iii)} yields $\sigma(d) \ge \sigma_{\mathrm{odd}}(d) > d\log_2 d \ge d\log_b d$ for all $d \ge 65535$ and every base $b \ge 2$ \textup{(}covering both $\log_2$ and $\ln$\textup{)}, while part~\textup{(i)} already gives
\[
  \liminf_{d\to\infty} \frac{\sigma_{\mathrm{odd}}(d)}{d\log_2 d} \ge 1
  \qquad\text{and}\qquad
  \liminf_{d\to\infty} \frac{\sigma_{\mathrm{odd}}(d)}{d\ln d} \ge \frac{1}{\ln 2} \approx 1.443.
\]
In fact, $\sigma_{\mathrm{odd}}(d) = \sigma(d)$ for every $d \ge 0$ \textup{(}Remark~\ref{rem:padOdd-role}\textup{)}.
Moreover, by the universal identity $2\,\tmin(f, T_1) = \tmin(f, T) + \deg f$ for all nonzero $f \in \F_2[x]$ \textup{(}Proposition~\ref{prop:duality}\textup{(iv))}, every degree-$d$ witness satisfying $\tmin(f, T) \ge B$ automatically satisfies $2\,\tmin(f, T_1) \ge B + d$.
\end{maintheorem}

\begin{remark}[Formalization in Lean~4]
\label{rem:formal}
The Lean~4 kernel checks the termination and duality results, the polynomial conjugacy identities, the $S_3$ orbit formula over $1\le\ell\le k\le n$, the specializations to $P_n,R_n$, the formula for $\hat{\tau}(P_n)$ and the finite-degree bounds of Theorem~\ref{thm:lower}. We use Lean~4~\cite{deMouraUllrich2021} with Mathlib (for background on the library see~\cite{mathlib2020}). Section~\ref{sec:formal} identifies the declarations, their hypotheses and the scope of the axiom audit.
We derive the statements about maxima and limits in the text.

\end{remark}

\subsection{Proof overview}

The heart of the proof of Theorem~\ref{thm:exact} is an exact orbit-level renormalization of $Q(n, 2^k - 1)$ under $S_3$: for every $2 \le k \le n$,
\[
  Q(n, 2^k - 1)
  \xrightarrow{S_3^{[2^{n+k}]}}
  Q(n, 2^k - 2)
  \xrightarrow{S_3^{[(k-2)2^{n+k}]}}
  Q(n, 2^{k-1}),
\]
where the second arrow is the $0$-step identity when $k = 2$ (since $2^k - 2 = 2^{k-1}$) and decomposes for $k \ge 3$ into the $k - 2$ tail-window transitions $Q(n, 2^k - 2^j) \xrightarrow{S_3^{[2^{n+k}]}} Q(n, 2^k - 2^{j+1})$ ($1 \le j \le k - 2$).
This is followed by the \emph{orbit coalescence} identity (Corollary~\ref{cor:top-half}(ii))
\[
  S_3^{[(2^{k-1} + 1)2^n]}\bigl(Q(n, 2^{k-1})\bigr)
  = S_3^{[2^n]}\bigl(Q(n, 2^{k-1} - 1)\bigr),
\]
which reduces $\tmin(Q(n, 2^{k-1}), S_3)$ to $2^{n+k-1} + \tmin(Q(n, 2^{k-1} - 1), S_3)$ even though the first orbit never visits $Q(n,2^{k-1}-1)$, as shown after Corollary~\ref{cor:top-half}.
For $0\le m<2^k$ and $k\le n$, we have $\deg Q(n,m)\le (2^k-1)(2^n+1)<2^{n+k}$. The identity $(x+1)^{2^{n+k}}=x^{2^{n+k}}+1$ implies that the iterate after $2^{n+k}$ steps is a truncation of the initial polynomial. Thus to identify this endpoint it suffices to determine its degree.
To make this chain completely explicit, we combine four structural ingredients:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item \emph{Truncation dynamics} (Section~\ref{sec:trunc}). We extend the truncation formula and degree comparison behind~\cite[Lemma~2.7(2)--(3)]{ABP2024} to arbitrary polynomials. Stopping-time monotonicity is used for odd polynomials. Theorem~\ref{thm:low-inv} lets us discard low terms when computing degrees under a strict margin condition.
  \item \emph{Lucas blocking and block-zero shift identity} (Section~\ref{sec:blockzero}): For $m<2^n$, using Lucas's theorem in characteristic~$2$, we decompose $(x+1)^{a\cdot 2^n} Q(n, m)$ into carry-free $2^n$-blocks $H_{a,m,B}(x)$ with error polynomials $E_{a,L}(x)$ (so multiplying further by $(x+1)^b$ with $b \le 2^n$ couples at most adjacent blocks $B$ and $B - 1$). The shift identity (\lean{blockZero\_shift\_identity}) pins down the exact degree after $(m+1)2^n$ steps for every $1 \le m < 2^n$, immediately yielding both the literal top-drop transition $S_3^{[2^{n+k}]}(Q(n, 2^k-1)) = Q(n, 2^k-2)$ and the half-power orbit coalescence reducing $\tmin(Q(n, 2^{k-1}), S_3)$ to $2^{n+k-1} + \tmin(Q(n, 2^{k-1}-1), S_3)$.
  \item \emph{Tail-window folding via $3$- and $4$-monomial reduction} (Section~\ref{sec:tail}): For each $1 \le j \le k-2$ and $m = 2^k - 2^j$, the remaining $2^j - 1$ windows $a \in [m+1, 2^k-1]$ are governed by a uniform \emph{master error-block identity} (\lean{EBlock\_mul\_pow\_d}) that turns the relevant blocks of the untruncated product at $b = d := 2^k - a$ into pure $2$-monomials. Low-term invariance then reduces the degree calculation in the second phase $b = d \to 2^n$ to the exact $S_3$-trajectories of a $3$-monomial $G_0$ (when $d = 2^r$, with $r := \lfloor \log_2 d \rfloor$) or a $4$-monomial $G_1$ (when $2^r < d < 2^{r+1}$), whose required degrees are determined via explicit gap jumps and geometric-series cancellation.
  \item \emph{Telescoping and multi-anchor odd padding} (Section~\ref{sec:exact-lower}): Summing over $j$ and $k$ yields Theorem~\ref{thm:exact} for all intermediate orbit polynomials $Q(n, 2^k - 2^{k-\ell})$ ($1 \le \ell \le k \le n$). We measure degree expansion by the largest ratio of consecutive endpoints. The two anchors $P_n, R_n$ cover $[4^n - 1, 4^{n+1} - 1)$ with degree-expansion factor at most $2 + O(2^{-n})$, yielding Theorem~\ref{thm:lower}(i)--(ii) via truncation monotonicity. Refining the partition with four intermediate orbit anchors $Q(n+1, 2^k - 2^{k-\ell})$ shrinks the degree-expansion factor from $2 + O(2^{-n})$ to $\frac{3}{2} + O(2^{-n})$, yielding Theorem~\ref{thm:lower}(iii) for all $d \ge 65535$.
\end{enumerate}
Section~\ref{sec:formal} documents the Lean~4 formalization, exact module line counts, \texttt{Nat} truncated-subtraction boundary conventions, axiom audits, and reproduction commands.

\section{Truncation Dynamics and Reversal Duality}
\label{sec:trunc}

Throughout this paper we work in $\F_2[x]$, where $-f = f$ and $f + f = 0$ for all $f$.
Recall from Section~\ref{sec:intro} that $[x^r]f := f_r \in \F_2$ for $f = \sum_r f_r x^r \in \F_2[x]$ and $\deg 0 = 0$ (matching Mathlib4's \lean{Polynomial.natDegree}).
For $D \in \N$, define the \emph{degree-$D$ truncation} (\lean{trunc}) by
\[
  \trunc{f}{D} := \sum_{r=0}^{D} f_r x^r.
\]
Clearly $\trunc{f + g}{D} = \trunc{f}{D} + \trunc{g}{D}$, $\trunc{\trunc{f}{D_2}}{D_1} = \trunc{f}{\min(D_1, D_2)}$, and $\trunc{g \cdot \trunc{f}{D_2}}{D_1} = \trunc{g f}{D_1}$ whenever $D_1 \le D_2$ (\lean{trunc\_mul\_trunc\_of\_le}), since coefficients of $f$ above degree $D_2$ cannot contribute to degree $\le D_1$ in the product $gf$.

\subsection{Universal truncation, shift invariance, and gap jumps}

For any nonzero $f \in \F_2[x]$ of degree $D$, the product $(x+1)f$ has degree $D+1$ and leading term $x^{D+1}$, so $S_3(f) = (x+1)f + x^{D+1} = \trunc{(x+1)f}{D}$ (\lean{S3\_eq\_trunc\_natDegree}).
The lowest nonzero coefficient of $f$ survives unchanged, so $S_3(f)\ne0$ and $v_x(S_3(f))=v_x(f)$. The truncation formula also holds for $f=0$ by definition.
In particular, $\deg(S_3(f)) \le \deg(f)$ (cf.~\cite[Lemma~2.7(1)]{ABP2024}; \lean{S3\_natDegree\_le}), so $t \mapsto \deg(S_3^{[t]}(f))$ is non-increasing (\lean{S3\_iter\_natDegree\_antitone}).
The next proposition records the universal truncation identity of Alon, Behajaina, and Paran~\cite[Lemma~2.7(2)]{ABP2024}, extended immediately from odd polynomials to all $f \in \F_2[x]$.

\begin{proposition}[Universal truncation; cf.~{\cite[Lemma~2.7(2)]{ABP2024}}; \lean{S3\_iter\_eq\_trunc}]
\label{prop:univ-trunc}
For every $f \in \F_2[x]$ and every $t \in \N$,
\[
  S_3^{[t]}(f) = \trunc{(x+1)^t f}{\deg(S_3^{[t]}(f))}.
\]
\end{proposition}

\begin{proof}
We induct on $t$. For $t = 0$, $S_3^{[0]}(f) = f = \trunc{f}{\deg f}$.
For the inductive step, set $g := S_3^{[t]}(f)$ and assume $g = \trunc{(x+1)^t f}{\deg g}$.
If $g = 0$, then $S_3(g) = 0$ and $\trunc{(x+1)^t f}{0} = 0$, whence $\trunc{(x+1)^{t+1} f}{0} = \trunc{(x+1)\trunc{(x+1)^t f}{0}}{0} = 0$.
If $g \neq 0$, set $D := \deg g$; by the product truncation identity (\lean{trunc\_mul\_trunc}) we obtain the one-step truncation formula (\lean{S3\_iter\_succ\_eq\_trunc\_prev}):
\begin{equation}
\label{eq:one-step-trunc}
  S_3(g) = \trunc{(x+1)g}{D}
         = \trunc{(x+1)\trunc{(x+1)^t f}{D}}{D}
         = \trunc{(x+1)^{t+1} f}{D}.
\end{equation}
Since $\deg(S_3(g)) \le D$, truncating~\eqref{eq:one-step-trunc} gives $S_3(g) = \trunc{(x+1)^{t+1} f}{\deg(S_3(g))}$.
\end{proof}

Part~\textup{(ii)} uses the Frobenius argument in~\cite[proof of Lemma~2.8]{ABP2024}. A related identity for the polynomial part of a Laurent series under $\mathcal P^{[2^\ell]}$ appears in~\cite[Lemma~3.1]{Inselmann2024}.

\begin{lemma}[Shift invariance and period-power collapse; \lean{S3\_iter\_X\_pow\_mul}, \lean{S3\_period\_power\_collapse}]
\label{lem:shift-collapse}
For all $f \in \F_2[x]$ and $s, t, \ell \in \N$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item $S_3^{[t]}(x^s f) = x^s S_3^{[t]}(f)$.
  \item If $\deg f < 2^\ell$, then $S_3^{[2^\ell]}(f) = \trunc{f}{\deg(S_3^{[2^\ell]}(f))}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For $t = 1$, if $f = 0$ then $S_3(0) = 0$ and the identity is trivial; if $f \neq 0$ then $\deg(x^s f) = s + \deg f$, so $S_3(x^s f) = (x+1)x^s f + x^{s+\deg f + 1} = x^s S_3(f)$.
Since $S_3(x^s h) = x^s S_3(h)$ holds for every $h \in \F_2[x]$, induction on $t$ yields $S_3^{[t]}(x^s f) = x^s S_3^{[t]}(f)$ for all $t \in \N$.
(ii) By Frobenius in characteristic~$2$, $(x+1)^{2^\ell} = x^{2^\ell} + 1$ (\lean{one\_add\_X\_pow\_two\_pow}).
Setting $D' := \deg(S_3^{[2^\ell]}(f)) \le \deg f < 2^\ell$, Proposition~\ref{prop:univ-trunc} gives
\[
  S_3^{[2^\ell]}(f) = \trunc{(x^{2^\ell} + 1)f}{D'} = \trunc{x^{2^\ell} f}{D'} + \trunc{f}{D'} = \trunc{f}{D'},
\]
since every term of $x^{2^\ell} f$ has degree at least $2^\ell > D'$.
\end{proof}

\needspace{9\baselineskip}
The gap argument of~\cite[Lemma~2.5]{ABP2024} identifies both the first drop time and the truncation bound at that time.

\begin{lemma}[Gap Jump Lemma; \lean{S3\_gap\_jump}, \lean{S3\_gap\_drop}, \lean{S3\_gap\_jump\_of\_coeff}]
\label{lem:gap-jump}
Let $f = x^D + g \in \F_2[x]$ with $g \neq 0$ and $\deg g < D$, and let $\Delta := D - \deg g \ge 1$.
Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item For every $0 \le i \le \Delta$, $S_3^{[i]}(f) = (x+1)^i g + x^D$.
  \item For every $0 \le i < \Delta$, $\deg(S_3^{[i]}(f)) = D$.
  \item At $i = \Delta$, the leading terms cancel: $\deg(S_3^{[\Delta]}(f)) < D$ and
  \[
    S_3^{[\Delta]}(f) = \trunc{(x+1)^{\Delta} f}{D - 1}.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), induct on $i \le \Delta$: the case $i = 0$ is immediate, and if $i < \Delta$ then $\deg((x+1)^i g) = i + \deg g < D$, so $\deg(S_3^{[i]}(f)) = D$ and
\[
  S_3^{[i+1]}(f) = (x+1)\bigl((x+1)^i g + x^D\bigr) + x^{D+1}
                 = (x+1)^{i+1} g + x^D + (x^{D+1} + x^{D+1})
                 = (x+1)^{i+1} g + x^D.
\]
Part~(ii) follows immediately. For (iii), at $i = \Delta$ we have $\deg((x+1)^\Delta g) = D$, so its leading term $x^D$ cancels the $+x^D$ in $S_3^{[\Delta]}(f) = (x+1)^\Delta g + x^D$, giving $\deg(S_3^{[\Delta]}(f)) \le D - 1$.
Moreover, for every $r \le D - 1$, $[x^r]\bigl((x+1)^\Delta x^D\bigr) = 0$ and $[x^r]x^D = 0$, so $[x^r]\bigl((x+1)^\Delta f\bigr) = [x^r]\bigl((x+1)^\Delta g\bigr) = [x^r]\bigl(S_3^{[\Delta]}(f)\bigr)$; taking $\trunc{\,\cdot\,}{D-1}$ yields the identity.
\end{proof}

We will apply this jump repeatedly to the original product. Write $f_t=S_3^{[t]}(f)$, $D=\deg f_t$, and suppose the next nonzero term below $x^D$ in $f_t$ is $x^{D-\Delta}$. By Lemma~\ref{lem:gap-jump}(iii), Proposition~\ref{prop:univ-trunc} and $D-1\le D$,
\[
 f_{t+\Delta}
 =\trunc{(x+1)^\Delta\trunc{(x+1)^t f}{D}}{D-1}
 =\trunc{(x+1)^{t+\Delta}f}{D-1}.
\]
The new degree may be strictly less than $D-1$. Since the lowest term survives, the new degree is the largest surviving exponent, which need not equal $D-\Delta$.

\begin{corollary}[One-sided gap stay; \lean{S3\_gap\_stay\_of\_coeff}]
\label{cor:gap-stay}
Let $f \in \F_2[x]$ be nonzero of degree $D$, and let $\Delta \in \N$ satisfy $\Delta \le D$.
If $[x^r]f = 0$ for every integer $r$ with $D - \Delta < r < D$, then $\deg(S_3^{[i]}(f)) = D$ for all $0 \le i < \Delta$.
\end{corollary}

\begin{proof}
If $\Delta = 0$, the claim is vacuous; assume $\Delta \ge 1$.
Write $f = x^D + g$ with $g := f + x^D$.
Since $f \in \F_2[x]$ is nonzero of degree $D$, its leading term $x^D$ cancels in $g$, so either $g = 0$ or $\deg g < D$.
If $g = 0$, then $f = x^D$, so Lemma~\ref{lem:shift-collapse}(i) and $S_3(1) = 1$ give $S_3^{[i]}(f) = x^D$ of degree $D$ for all $i \in \N$.
If $g \neq 0$, then by hypothesis $\deg g \le D - \Delta < D$, so $D - \deg g \ge \Delta$ and Lemma~\ref{lem:gap-jump}(ii) yields $\deg(S_3^{[i]}(f)) = D$ for all $0 \le i < \Delta$.
\end{proof}

\subsection{Low-term invariance and truncation monotonicity}

We now introduce \emph{low-term invariance} (Theorem~\ref{thm:low-inv}), a tool used to isolate top blocks in Section~\ref{sec:tail}, and record the degree-level extension of Alon--Behajaina--Paran's truncation monotonicity~\cite[Lemma~2.7(3)]{ABP2024} (Proposition~\ref{prop:trunc-mono}), used to pad degrees in Section~\ref{sec:exact-lower}.
The intuition behind low-term invariance is finite propagation speed: each step of $S_3$ multiplies by $(x+1)$ and strips the leading term, so any coefficient discrepancy at degrees $\le L$ can propagate upward by at most $+1$ degree per step; as long as $L + t$ stays strictly below $\deg(S_3^{[t]}(g))$, lower-degree terms can never reach the leading term and therefore cannot alter any degree along the first $t$ iterates.

\begin{theorem}[Low-Term Invariance; \lean{S3\_low\_term\_invariance}]
\label{thm:low-inv}
Let $f, g \in \F_2[x]$ and $L, t \in \N$.
Suppose that $[x^r]f = [x^r]g$ for all $r > L$ and that $L + t < \deg(S_3^{[t]}(g))$.
Then for every $0 \le i \le t$,
\[
  \deg\bigl(S_3^{[i]}(f)\bigr) = \deg\bigl(S_3^{[i]}(g)\bigr)
  \qquad\text{and}\qquad
  [x^r]\bigl(S_3^{[i]}(f)\bigr) = [x^r]\bigl(S_3^{[i]}(g)\bigr) \quad (\forall\, r > L + i).
\]
\end{theorem}

\begin{proof}
We induct on $i \le t$. Note that whenever two polynomials $p, q$ agree at all degrees $r > M$ with $M \in \N$ and $M < \deg q$, we have $\deg q \ge 1$ (so $q \neq 0$, whence $[x^{\deg q}]p = [x^{\deg q}]q = 1$ and $[x^r]p = 0$ for all $r > \deg q$) and therefore automatically $\deg p = \deg q$.
For $i = 0$, $L \le L + t < \deg(S_3^{[t]}(g)) \le \deg g$, so $\deg f = \deg g$.
Assuming the claim for $i < t$, we have $L + i < L + (i+1) \le L + t < \deg(S_3^{[t]}(g)) \le \deg(S_3^{[i+1]}(g)) \le \deg(S_3^{[i]}(g))$, so both $S_3^{[i]}(f)$ and $S_3^{[i]}(g)$ are nonzero of the same degree $D_i$.
For any $r > L + i + 1$, both $r - 1 > L + i$ and $r > L + i$, hence
\[
  [x^r]\bigl(S_3^{[i+1]}(f)\bigr)
  = [x^{r-1}]\bigl(S_3^{[i]}(f)\bigr) + [x^r]\bigl(S_3^{[i]}(f)\bigr) + [x^r]x^{D_i + 1}
  = [x^r]\bigl(S_3^{[i+1]}(g)\bigr),
\]
which implies $\deg(S_3^{[i+1]}(f)) = \deg(S_3^{[i+1]}(g))$ since $L + i + 1 < \deg(S_3^{[i+1]}(g))$.
\end{proof}

\begin{proposition}[Truncation monotonicity; cf.~{\cite[Lemma~2.7(3)]{ABP2024}}; \lean{S3\_trunc\_monotone}, \lean{stopTime\_S3\_le\_of\_trunc}]
\label{prop:trunc-mono}
Let $f, g \in \F_2[x]$ satisfy $\deg g \le \deg f$ and $\trunc{f}{\deg g} = g$.
Then $\deg(S_3^{[t]}(g)) \le \deg(S_3^{[t]}(f))$ for all $t \in \N$.
In particular, if both $f$ and $g$ are odd, then $\tmin(g, S_3) \le \tmin(f, S_3)$.
\end{proposition}

\begin{proof}
We induct on $t$; the base case $t = 0$ is $\deg g \le \deg f$.
Assuming $\deg(S_3^{[t]}(g)) \le \deg(S_3^{[t]}(f))$, set $r := \deg(S_3^{[t+1]}(g))$.
If $r = 0$, the inequality $0 \le \deg(S_3^{[t+1]}(f))$ is trivial.
Otherwise $r > 0$, so $S_3^{[t+1]}(g) \neq 0$, whence $S_3^{[t]}(g) \neq 0$ and $S_3^{[t]}(f) \neq 0$ (since $0 < r \le \deg(S_3^{[t]}(g)) \le \deg(S_3^{[t]}(f))$).
Moreover $r \le \deg(S_3^{[t]}(g)) \le \deg(S_3^{[t]}(f))$ and $r \le \deg(S_3^{[t]}(g)) \le \deg g$.
Using the one-step truncation identity~\eqref{eq:one-step-trunc} (\lean{S3\_iter\_succ\_eq\_trunc\_prev}) and the fact that $[x^r](pq) = \sum_{i=0}^r ([x^{r-i}]p)([x^i]q)$ depends only on coefficients of $q$ up to degree $r \le \deg g$ (\lean{coeff\_mul\_trunc\_eq}), we compute
\begin{align*}
  [x^r]\bigl(S_3^{[t+1]}(f)\bigr)
  &= [x^r]\bigl((x+1)^{t+1} f\bigr)
   = [x^r]\bigl((x+1)^{t+1} \trunc{f}{\deg g}\bigr)\\
  &= [x^r]\bigl((x+1)^{t+1} g\bigr)
   = [x^r]\bigl(S_3^{[t+1]}(g)\bigr) = 1,
\end{align*}
so $\deg(S_3^{[t+1]}(f)) \ge r$.
For the stopping-time consequence, let $t_0 := \tmin(f, S_3)$ (which exists for odd $f$ by Proposition~\ref{prop:duality} below).
Then $\deg(S_3^{[t_0]}(g)) \le \deg(S_3^{[t_0]}(f)) = \deg(1) = 0$; since $S_3$ preserves oddness ($S_3(h)(0) = (0+1)h(0) + 0 = 1$ whenever $h(0) = 1$, \lean{S3\_iter\_coeff\_zero\_of\_odd}), $S_3^{[t_0]}(g) = 1$, and thus $\tmin(g, S_3) \le t_0$.
\end{proof}

\subsection{Reversal duality and universal termination}

For a nonzero polynomial $f \in \F_2[x]$ of degree $D$, its \emph{reversal} is $\rev{f}(x) := x^D f(x^{-1})$, with $\rev{0} := 0$ (\lean{Polynomial.reverse}; denoted $\widehat{f}$ in~\cite{ABP2024}).
When $f$ is odd ($f(0) = 1$), $\rev{f}$ is again odd with $\deg\rev{f} = \deg f$ and $\rev{\rev{f}} = f$ (\lean{reverse\_reverse\_of\_odd}).
The following proposition collects the reversal duality of Alon, Behajaina, and Paran~\cite[Lemmas~2.2 and~2.4]{ABP2024} and the shortcut identity of~\cite[Section~1]{Inselmann2024}.

\begin{proposition}[Reversal duality and universal termination; \lean{terminates\_S3\_of\_odd}, \lean{rev\_T3\_eq\_S3\_rev}, \lean{stopTime\_T\_eq\_two\_mul\_S3\_add\_natDegree}, \lean{stopTime\_T1\_eq\_S3\_add\_natDegree}, \lean{terminates\_T\_of\_ne\_zero}, \lean{terminates\_T1\_of\_ne\_zero}, \lean{two\_mul\_stopTime\_T1\_eq\_stopTime\_T\_add\_natDegree}]
\label{prop:duality}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item Every odd polynomial $f \in \F_2[x]$ terminates under $S_3$.
  \item For every odd $f \in \F_2[x]$, $\rev{T_3(f)} = S_3(\rev{f})$. Moreover $f$ terminates under $T_3$ with $\tmin(f,T_3)=\tmin(\rev{f},S_3)$ (\lean{stopTime\_T3\_eq\_S3\_rev}).
  \item For every odd $f \in \F_2[x]$, $f$ terminates under both $T$ and $T_1$, and
  \[
    \tmin(f, T) = 2\,\tmin(\rev{f}, S_3) + \deg f,
    \qquad
    \tmin(f, T_1) = \tmin(\rev{f}, S_3) + \deg f.
  \]
  \item Every nonzero $f \in \F_2[x]$ terminates under both $T$ and $T_1$, with
  \[
    \tmin(f, T) = v_x(f) + \tmin\bigl(\stripX(f), T\bigr),
    \qquad
    \tmin(f, T_1) = v_x(f) + \tmin\bigl(\stripX(f), T_1\bigr),
  \]
  and satisfies the universal identity $2\,\tmin(f, T_1) = \tmin(f, T) + \deg f$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Strong induction on $\deg f$: if $\deg f = 0$ then $f = 1$; if $\deg f = D > 0$, write $f = x^D + g$ with $g(0) = 1$ (so $g \neq 0$) and $\deg g < D$. By Lemma~\ref{lem:gap-jump}(iii), $\deg(S_3^{[D - \deg g]}(f)) < D$, and $S_3^{[D - \deg g]}(f)$ remains odd, completing the induction.

(ii) Let $h_1 := (x+1)f + 1$.
Since $f$ is odd, $f \neq 0$, so $\deg((x+1)f) = \deg f + 1 \ge 1 > 0 = \deg 1$; hence $h_1 \neq 0$ and $\deg h_1 = \deg f + 1$.
Because $h_1 = x^{v_x(h_1)} T_3(f)$, dividing out factors of $x$ leaves the reversal unchanged: $\rev{T_3(f)} = \rev{h_1}$.
Since $\rev{x+1} = x+1$ and $\deg \rev{f} = \deg f$, reversing $h_1 = (x+1)f + 1$ gives
\[
  \rev{h_1} = \rev{(x+1)f} + x^{\deg f + 1} = (x+1)\rev{f} + x^{\deg \rev{f} + 1} = S_3(\rev{f}).
\]
Since $T_3(f)$ is again odd, induction gives $\rev{T_3^{[t]}(f)}=S_3^{[t]}(\rev{f})$ for every $t\ge0$. Reversal is an involution on odd polynomials and fixes $1$, so the sets of hitting times agree. They are nonempty by (i).

(iii) We induct on $k := \tmin(\rev{f}, S_3)$.
If $k = 0$, then $\rev{f} = 1$, hence $f = 1$, $\deg f = 0$, and $\tmin(1, T) = \tmin(1, T_1) = 0$.
If $k \ge 1$, then $f \neq 1$. Set $h_1 := (x+1)f + 1$ (so $h_1(0) = 0$ and $\deg h_1 = \deg f + 1 \ge 2$, whence $h_1 \neq 0$), $r := v_x(h_1) \ge 1$, and $g := T_3(f) = \stripX(h_1)$.
By (ii), $\rev{g} = S_3(\rev{f})$, so $\tmin(\rev{g}, S_3) = k - 1$.
Under $T$, starting from $f$ takes $1$ odd step to reach $h_1$ followed by $r$ divisions by $x$ to reach $g$, never hitting $1$ earlier (since $f \neq 1$ and the intermediate polynomials have constant term $0$), so $\tmin(f, T) = (r + 1) + \tmin(g, T)$.
Under $T_1$, the first step already divides by $x$ ($T_1(f) = h_1 / x$), followed by $r - 1$ divisions by $x$, so $\tmin(f, T_1) = r + \tmin(g, T_1)$.
Since $\deg f + 1 = \deg h_1 = r + \deg g$, the induction hypothesis for $g$ gives
\begin{align*}
  \tmin(f, T) &= (r + 1) + 2(k - 1) + \deg g = 2k + (r + \deg g - 1) = 2k + \deg f,\\
  \tmin(f, T_1) &= r + (k - 1) + \deg g = k + (r + \deg g - 1) = k + \deg f.
\end{align*}

(iv) Write any nonzero $f \in \F_2[x]$ as $f = x^v g$, where $v := v_x(f)$ and $g := \stripX(f)$ is odd (so $\deg f = v + \deg g$).
Applying either $T$ or $T_1$ exactly $v$ times divides out $x^v$ and reaches $g$ without visiting~$1$ earlier (since $x^j g$ has constant term $0$ for all $1 \le j \le v$).
Thus $f$ terminates under both $T$ and $T_1$ by~(iii), with $\tmin(f, T) = v + \tmin(g, T)$ and $\tmin(f, T_1) = v + \tmin(g, T_1)$.
Eliminating $\tmin(\rev{g}, S_3)$ from~(iii) gives $2\,\tmin(g, T_1) = \tmin(g, T) + \deg g$, whence
\[
  2\,\tmin(f, T_1)
  = 2v + \tmin(g, T) + \deg g
  = \bigl(v + \tmin(g, T)\bigr) + (v + \deg g)
  = \tmin(f, T) + \deg f. \qedhere
\]
\end{proof}

\section{Characteristic-\texorpdfstring{$2$}{2} Lucas Blocking and Block-Zero Trajectories}
\label{sec:blockzero}

\subsection{Lucas's theorem and carry-free \texorpdfstring{$2^n$}{N}-block decomposition}

For $u, a \in \N$, let $u \bitand a$ denote their bitwise binary \textsc{and}, and write $u \submask a$ if $u$ is a \emph{bitwise submask} of $a$, meaning $u \bitand a = u$ (equivalently, every binary bit set in $u$ is set in $a$).
Writing $a=\sum_{i\in I}2^i$ with distinct bits gives $(x+1)^a=\prod_{i\in I}(1+x^{2^i})$ by Frobenius. Each subset of $I$ produces a distinct exponent by uniqueness of binary expansion, including the empty subset for exponent zero. This proves Lucas's theorem modulo~$2$ (\lean{coeff\_one\_add\_X\_pow})
\begin{equation}
\label{eq:lucas}
  [x^u](x+1)^a = \begin{cases}
    1 & \text{if } u \submask a,\\
    0 & \text{otherwise.}
  \end{cases}
\end{equation}
We will repeatedly use two elementary identities.
\begin{itemize}[leftmargin=2em]
  \item \emph{Blockwise submask splitting} (\lean{submask\_block\_iff}): for $A,B,r\in\N$ with $B < 2^r$, $u \submask (A \cdot 2^r + B)$ if and only if $\lfloor u / 2^r \rfloor \submask A$ and $(u \bmod 2^r) \submask B$.
  \item \emph{Geometric-series cancellation} (\lean{one\_add\_X\_pow\_sub\_mul\_geom}): for $r,n,c\in\N$ with $r\le n$ (empty sum if $c=0$),
  \begin{equation}
  \label{eq:geom}
    (x+1)^{2^n - 2^r}\bigl(1 + x^{c \cdot 2^r}\bigr)
    = (1 + x^{2^n}) \sum_{i=0}^{c-1} x^{i \cdot 2^r},
  \end{equation}
  because $(1 + x^{2^r})\sum_{i=0}^{c-1} x^{i\cdot 2^r} = 1 + x^{c\cdot 2^r}$ and $(x+1)^{2^n - 2^r}(x+1)^{2^r} = (x+1)^{2^n} = 1 + x^{2^n}$.
\end{itemize}

Write $N=2^n$ for $n\in\N$.
In $Q(n,m)=\sum_{s=0}^m x^{sN}x^s$, multiplication by $(x+1)^{aN}=(x^N+1)^a$ shifts terms by multiples of $N$. For $m<N$ the offsets $s$ lie in $[0,N)$, so distinct blocks do not overlap. A further factor $(x+1)^b$ with $b\le N$ then couples at most adjacent blocks.
To capture this structure in $(x+1)^{a N + b} Q(n, m)$, define for $a, m, B, L \in \N$ the \emph{block polynomial} (\lean{HBlock}) and the \emph{low error polynomial} (\lean{EBlock}):
\[
  H_{a, m, B}(x) := \sum_{\substack{u \submask a \\ 0 \le B - u \le m}} x^{B - u},
  \qquad
  E_{a, L}(x) := \sum_{\substack{v \submask a \\ v < L}} x^v.
\]

\begin{proposition}[Block decomposition and $H$--$E$ relation; \lean{one\_add\_X\_pow\_mul\_polyQ\_blocks}, \lean{coeff\_one\_add\_X\_pow\_mul\_polyQ\_block}, \lean{X\_pow\_mul\_HBlock}]
\label{prop:blocks}
Let $n, a, b, m \in \N$ and $N = 2^n$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item We have the exact block expansion
  \[
    (x+1)^{a N} Q(n, m) = \sum_{B=0}^{a + m} x^{B N} H_{a, m, B}(x).
  \]
  \item If $m < N$, $b \le N$, and $0 \le r < N$, then for every $B \in \N$ only blocks $B$ and $B - 1$ contribute to degree $BN + r$ (writing $\mathbf{1}_{\mathcal{E}} \in \F_2$ for the indicator of a predicate $\mathcal{E}$, with the convention $H_{a, m, -1} := 0$):
  \begin{align*}
    [x^{BN + r}]\bigl((x+1)^{aN + b} Q(n, m)\bigr)
    &= \mathbf{1}_{B \le a+m}\,[x^r]\bigl((x+1)^b H_{a,m,B}\bigr)\\
    &\quad + \mathbf{1}_{1 \le B \le a+m+1}\,[x^{N+r}]\bigl((x+1)^b H_{a,m,B-1}\bigr).
  \end{align*}
  \item If $B \le m$ and $B \le a$, then
  \[
    x^{a - B} H_{a, m, B}(x) = (x+1)^a + E_{a, a - B}(x).
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Since $(x+1)^{aN} = (x^N + 1)^a = \sum_{u \submask a} x^{uN}$, multiplying by $Q(n, m) = \sum_{s=0}^m x^{sN + s}$ and grouping by $B = u + s \in [0, a + m]$ gives $\sum_{B=0}^{a+m} x^{BN} \sum_{u \submask a,\, 0 \le B - u \le m} x^{B - u} = \sum_{B=0}^{a+m} x^{BN} H_{a,m,B}(x)$.

(ii) Multiplying (i) by $(x+1)^b$ gives $\sum_{i=0}^{a+m} x^{iN}\bigl((x+1)^b H_{a,m,i}\bigr)$. Since every summand $x^{i-u}$ of $H_{a,m,i}$ satisfies $0 \le i - u \le \min(i, m)$, we have $\deg H_{a,m,i} \le \min(i, m) \le m$ (\lean{HBlock\_natDegree\_le}), so each product $(x+1)^b H_{a,m,i}$ has degree at most $b + m < 2N$.
Hence any block $i$ with $i + 2 \le B$ contributes zero at degree $BN + r$, as does any block $i > B$.

(iii) Setting $v = (a - B) + (B - u) = a - u$ and noting for $0\le u\le a$ that $u \submask a \iff (a - u) \submask a$ (in binary, subtracting a submask $u$ from $a$ has no borrows and clears the bits of $u$, \lean{submask\_sub\_iff}), the condition $0 \le B - u \le m$ (given $B \le m$ and $B \le a$) becomes simply $a - B \le v \le a$.
Thus $x^{a-B} H_{a,m,B}(x) = \sum_{v \submask a,\, v \ge a - B} x^v = (x+1)^a + E_{a, a-B}(x)$ in characteristic~$2$.
\end{proof}

\subsection{The Block-Zero Shift Identity and exact degree at \texorpdfstring{$(m+1)2^n$}{(m+1)N}}

For every $n, m \in \N$, the geometric series $Q(n, m)$ satisfies $(1 + x^{2^n + 1}) Q(n, m) = 1 + x^{(m+1)(2^n + 1)}$ (\lean{polyQ\_mul\_one\_add\_X\_pow}).
For $1 \le m < N = 2^n$, we use a shift identity to track the initial $(m+1)2^n$ steps of $S_3$ on $Q(n, m)$: for $2 \le m < N$, after an initial $(N + 1)$-step jump, each of the next $m - 1$ jumps of length $N - 1$ shifts the top coefficient window down by $1$ degree without change, while the $m$-th jump of length $N - 1$ (starting at step $t_m := m(N - 1) + 2$) brings the lower boundary $t_m - 1$ strictly inside the active gap $(mN - (N - 1), mN)$, creating a new term at degree $t_m-2$ and triggering a short $(m - 1)$-step jump into block $m - 1$ (whereas at $m = 1$, the initial $(N + 1)$-step jump is followed directly by an $(N - 1)$-step drop to~$1$).

\begin{lemma}[Block-Zero Shift Identity; \lean{blockZero\_shift\_identity}]
\label{lem:bz-shift}
For all $n, m \in \N$ and every integer $t \ge 1$,
\begin{equation}
\label{eq:bz-shift}
  x(x+1)^{t + 2^n - 1} Q(n, m) + (x+1)^t Q(n, m)
  = (x+1)^{t - 1}\bigl(1 + x^{(m+1)(2^n + 1)}\bigr).
\end{equation}
Consequently, for $1 \le r < (m+1)(2^n + 1)$:
\begin{itemize}[leftmargin=2em]
  \item if $r \ge t$, then $[x^{r-1}]\bigl((x+1)^{t+2^n-1} Q(n, m)\bigr) = [x^r]\bigl((x+1)^t Q(n, m)\bigr)$ \textup{(\lean{blockZero\_shift\_coeff\_eq})};
  \item if $t \ge 2$ and $r = t - 1$, then $[x^{t-2}]\bigl((x+1)^{t+2^n-1} Q(n, m)\bigr) = [x^{t-1}]\bigl((x+1)^t Q(n, m)\bigr) + 1$ \textup{(\lean{blockZero\_shift\_coeff\_flip})}.
\end{itemize}
\end{lemma}

\begin{proof}
In $\F_2[x]$, since $(x+1)^{2^n} = x^{2^n} + 1$, we have
\[
  (x+1)\bigl(x(x+1)^{2^n - 1} + 1\bigr)
  = x(x+1)^{2^n} + (x+1)
  = x(x^{2^n} + 1) + x + 1
  = 1 + x^{2^n + 1}.
\]
Multiplying by $(x+1)^{t-1} Q(n, m)$ and applying $(1 + x^{2^n + 1})Q(n, m) = 1 + x^{(m+1)(2^n+1)}$ gives~\eqref{eq:bz-shift}.
Writing $Q=Q(n,m)$ and extracting $[x^r]$ for $1 \le r < (m+1)(2^n + 1)$ gives $[x^{r-1}]\bigl((x+1)^{t+2^n-1} Q\bigr) + [x^r]\bigl((x+1)^t Q\bigr) = [x^r](x+1)^{t-1}$, which vanishes for $r \ge t$ and equals $1$ for $r = t - 1$.
\end{proof}

The stopping time in part~\textup{(i)} below also follows from~\cite[Corollary~3.4]{ABP2024}. Their $f_{a,b,n'}$ with $(a,b,n')=(N+1,0,1)$ equals $Q(n,1)$ for $N=2^n$, $n\ge1$. Since $N<N+1\le2N$, their formula gives $\tmin(Q(n,1),T)=4N+N+1$. By self-reciprocity and Proposition~\ref{prop:duality}(iii), the $S_3$ time is $2N$. We give the direct argument to initialize the general trajectory.

\begin{theorem}[Block-Zero Trajectory; \lean{S3\_polyQ\_one\_exact}, \lean{S3\_polyQ\_one\_stopTime}, \lean{blockZero\_natDegree}]
\label{thm:blockzero}
Let $n \ge 1$ and $N = 2^n$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item For $m = 1$, $S_3^{[2^{n+1}]}(Q(n, 1)) = 1$ and $\tmin(Q(n, 1), S_3) = 2^{n+1}$.
  \item For every $1 \le m < 2^n$,
  \[
    \deg\bigl(S_3^{[(m+1)N]}(Q(n, m))\bigr) = (m - 1)(N + 1).
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
First, for any $m \ge 1$, the two highest terms of $Q(n, m)$ are $x^{m(N+1)}$ and $x^{(m-1)(N+1)}$, separated by a gap of $\Delta = N + 1$.
By Lemma~\ref{lem:gap-jump}, the degree remains $m(N+1)$ for $0 \le i \le N$ (\lean{S3\_polyQ\_stay\_N}), and at $t_1 = N + 1$ we obtain
\[
  S_3^{[N+1]}(Q(n, m))
  = \trunc{(x+1)^{N+1} Q(n, m)}{m(N+1) - 1}
  = 1 + (x + x^N) Q(n, m - 1)
\]
(\lean{S3\_polyQ\_step1}), using $(x+1)^{N+1} = (1 + x^{N+1}) + (x + x^N)$ and $(1 + x^{N+1})Q(n, m) = 1 + x^{(m+1)(N+1)}$.

For (i), setting $m = 1$ gives $S_3^{[N+1]}(Q(n, 1)) = 1 + x + x^N$ of degree $N$ with gap $N - 1$ down to $x$.
By Lemma~\ref{lem:gap-jump}(ii), $\deg S_3^{[s]}(Q(n, 1)) = N$ for $N + 1 \le s < 2N$, so the degree is positive for every $0 \le s < 2N$.
At $s = (N + 1) + (N - 1) = 2N = 2^{n+1}$, Lemma~\ref{lem:gap-jump}(iii) gives
\begin{align*}
  S_3^{[2^{n+1}]}\bigl(Q(n, 1)\bigr)
  &= \trunc{(x+1)^{N-1} S_3^{[N+1]}(Q(n, 1))}{N - 1}\\
  &= \trunc{(x+1)^{2^{n+1}} Q(n, 1)}{N - 1}
   = \trunc{Q(n, 1)}{N - 1} = 1,
\end{align*}
where the second equality uses Proposition~\ref{prop:univ-trunc} and product truncation (\lean{trunc\_mul\_trunc\_of\_le}, since $N - 1 < N = \deg(S_3^{[N+1]}(Q(n, 1)))$) and the third uses $(x+1)^{2^{n+1}} = x^{2^{n+1}} + 1$ with $2^{n+1} > N - 1$.
This proves $\tmin(Q(n, 1), S_3) = 2^{n+1}$.

For (ii), the case $m = 1$ follows from (i). Assume $2 \le m < N$ (so $N \ge 4$).
Here we again write $Q=Q(n,m)$.
Define $t_i := i(N - 1) + 2$ and $D_i := m(N + 1) - i$ for $1 \le i \le m+1$ (we use $D_i$ only up to $m$).
We claim by induction on $i$ for $1\le i\le m$ (\lean{blockZero\_induct}) that $\deg(S_3^{[t_i]}(Q)) = D_i$ and that inside $[D_i - (N - 1), D_i]$ the polynomial $(x+1)^{t_i} Q(n, m)$ has nonzero coefficients precisely at the two endpoints $D_i$ and $D_i - (N - 1)$.
At $i = 1$, $t_1 = N + 1$, $D_1 = m(N+1) - 1$, and $S_3^{[N+1]}(Q) = 1 + (x + x^N)Q(n, m - 1)$ directly has top two terms $x^{m(N+1)-1}$ and $x^{(m-1)(N+1)+1}$ (\lean{blockZero\_step1\_spec}).
For $i \to i + 1$ ($1 \le i < m$), Lemma~\ref{lem:gap-jump} (combined with Proposition~\ref{prop:univ-trunc} and product truncation) advances by $N - 1$ steps to $t_{i+1} = t_i + (N - 1)$, giving $S_3^{[t_{i+1}]}(Q) = \trunc{(x+1)^{t_{i+1}} Q}{D_i - 1}$.
Because $D_i-(N-1)-t_i=(m-i-1)N+m-1\ge0$ for $i < m$, the first bullet of Lemma~\ref{lem:bz-shift} shifts the entire coefficient window $[D_i - (N - 1), D_i]$ down by $1$ without alteration, establishing the inductive hypothesis at $i + 1$.

At $i = m$, we have $t_m = mN - m + 2$ and $D_m = mN$.
One more gap jump of length $N - 1$ reaches $t_{m+1} = (m + 1)N - m + 1$ with truncation bound $mN - 1$.
Because $D_m = mN \ge t_m$, the equality bullet of Lemma~\ref{lem:bz-shift} at $r = D_m$ shifts the leading $1$-bit from $mN$ to $mN - 1$, so $\deg(S_3^{[t_{m+1}]}(Q)) = mN - 1$.
Meanwhile $r = t_m - 1 = mN - m + 1$ lies strictly inside the zero gap $(D_m - (N - 1), D_m)$, so the \emph{flip} bullet of Lemma~\ref{lem:bz-shift} creates a new $1$-bit at $t_m - 2 = (mN - 1) - (m - 1)$, while all degrees strictly between $t_m - 2$ and $mN - 1$ remain $0$ by the equality bullet.
Hence the final gap jump determined by the terms at $mN-1$ and $t_m-2$ has length $m - 1$ and reaches $t_{m+1} + (m - 1) = (m + 1)N$ with
\[
  S_3^{[(m+1)N]}(Q(n, m)) = \trunc{(x+1)^{(m+1)N} Q(n, m)}{mN - 2}.
\]
By Proposition~\ref{prop:blocks}(ii) with $a = m + 1$ and $b = 0$ (since $\deg H_{m+1, m, m-2} \le m - 2 < N$, block $m - 2$ does not spill into block $m - 1$), the coefficients in block $B = m - 1$ (degrees $(m-1)N + r'$, $0 \le r' < N$) equal $[x^{r'}] H_{m+1, m, m-1}(x)$.
Since $\deg H_{m+1, m, m-1} \le m - 1$ and $u = 0 \submask (m + 1)$ yields the term $x^{m-1}$, we have $\deg H_{m+1, m, m-1} = m - 1$ (\lean{HBlock\_natDegree\_of\_le}).
Because $m \le N - 1$, we have $(m - 1)(N + 1) = mN - (N - m + 1) \le mN - 2$ (with equality at $m = N - 1$), while every term of block $m$ has degree at least $mN > mN - 2$; hence the highest nonzero coefficient in $[0, mN - 2]$ occurs precisely at $(m - 1)N + (m - 1) = (m - 1)(N + 1)$.
\end{proof}

Two immediate corollaries of Theorem~\ref{thm:blockzero} supply the first and last transitions of our renormalization chain:

\begin{corollary}[Top Drop and Half-Power Reduction; \lean{top\_drop\_collapse}, \lean{half\_power\_orbit}, \lean{half\_power\_reduction}]
\label{cor:top-half}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item For all $1 \le k \le n$,
  \[
    S_3^{[2^{n+k}]}\bigl(Q(n, 2^k - 1)\bigr) = Q(n, 2^k - 2).
  \]
  \item For all $2 \le k \le n$,
  \[
    S_3^{[(2^{k-1}+1)2^n]}\bigl(Q(n, 2^{k-1})\bigr) = S_3^{[2^n]}\bigl(Q(n, 2^{k-1} - 1)\bigr),
  \]
  and consequently
  \[
    \tmin\bigl(Q(n, 2^{k-1}),\, S_3\bigr) = 2^{n+k-1} + \tmin\bigl(Q(n, 2^{k-1} - 1),\, S_3\bigr).
  \]
\end{enumerate}
\end{corollary}

\begin{proof}
(i) Set $m = 2^k - 1 \in [1, 2^n - 1]$, so $(m+1)2^n = 2^{n+k}$ and $\deg Q(n, m) = (2^k - 1)(2^n + 1) < 2^{n+k}$.
By Lemma~\ref{lem:shift-collapse}(ii) and Theorem~\ref{thm:blockzero}(ii),
\[
  S_3^{[2^{n+k}]}(Q(n, 2^k - 1)) = \trunc{Q(n, 2^k - 1)}{(2^k - 2)(2^n + 1)} = Q(n, 2^k - 2).
\]

(ii) Set $m = 2^{k-1} \in [2, 2^n - 1]$ and $D := (2^{k-1} - 1)(2^n + 1)$.
By Theorem~\ref{thm:blockzero}(ii) and Lemma~\ref{lem:gap-jump}(ii) (applied to the leading gap $\Delta = 2^n + 1$ of $Q(n, m - 1)$; \lean{S3\_polyQ\_stay\_N}), respectively,
\[
  \deg\bigl(S_3^{[(m+1)2^n]}(Q(n, m))\bigr) = D = \deg\bigl(S_3^{[2^n]}(Q(n, m - 1))\bigr).
\]
Because $(m+1)2^n = 2^{n+k-1} + 2^n$ and $D < 2^{n+k-1}$, Proposition~\ref{prop:univ-trunc} and $(x+1)^{2^{n+k-1}} = x^{2^{n+k-1}} + 1$ give
\begin{align*}
  S_3^{[(m+1)2^n]}\bigl(Q(n, m)\bigr)
  &= \trunc{(x^{2^{n+k-1}} + 1)(x+1)^{2^n} Q(n, m)}{D}\\
  &= \trunc{(x+1)^{2^n} \trunc{Q(n, m)}{D}}{D}\\
  &= \trunc{(x+1)^{2^n} Q(n, m - 1)}{D}
   = S_3^{[2^n]}\bigl(Q(n, m - 1)\bigr).
\end{align*}
Since $D > 0$, neither orbit reaches $1$ prior to this meeting point (by degree antitonicity), so $\tmin(Q(n, m), S_3) = (m + 1)2^n + \tmin(S_3^{[2^n]}(Q(n, m - 1)), S_3) = 2^{n+k-1} + \tmin(Q(n, m - 1), S_3)$.
\end{proof}

In fact $Q(n,m-1)$ itself never occurs on the orbit of $Q(n,m)$ in (ii). A visit would precede the first hit of $1$, since $S_3(1)=1$ and $D>0$. Subtracting the two stopping times would place it exactly at $mN$, where $N=2^n$. But at $t_m=mN-m+2$ the degree is $mN$ with gap $N-1$ by the proof of Theorem~\ref{thm:blockzero}. Since $0\le mN-t_m=m-2<N-1$, the degree at $mN$ is still $mN>D$.

\section{Tail-Window Folding and \texorpdfstring{$3$- and $4$}{3- and 4}-Monomial Reductions}
\label{sec:tail}

We now prove the central combinatorial engine of the paper: for every $1 \le j \le k - 2$ and $k \le n$,
\[
  S_3^{[2^{n+k}]}\bigl(Q(n, 2^k - 2^j)\bigr) = Q(n, 2^k - 2^{j+1}).
\]
Fix integers $1 \le j$, $j + 2 \le k$, and $k \le n$, and set
\[
  N := 2^n, \qquad K := 2^k, \qquad J := 2^j, \qquad m := K - J.
\]
We abbreviate $Q=Q(n,m)$. Note that $2 \le J$, $4J \le K \le N$, and $m < N$.
By Theorem~\ref{thm:blockzero}(ii), at step $(m+1)N$ the degree of $S_3^{[(m+1)N]}(Q(n, m))$ equals $(m-1)(N+1)$.
It remains to advance across the $J - 1$ tail windows $a \in \{m + 1, m + 2, \dots, K - 1\}$, each of length $N$, until step $KN = 2^{n+k}$.

\subsection{The master error-block identity and \texorpdfstring{$2$}{2}-monomial block formulas}

For each window $a \in [m + 1, K - 1]$, put
\[
  d := K - a \in [1, J - 1],
  \qquad
  r := \lfloor \log_2 d \rfloor,
  \qquad
  R := 2^r,
  \qquad
  C := 2m - a = K - 2J + d
\]
(here the window offset $d$ and power $R = 2^r$ are local to Section~\ref{sec:tail} and Appendix~\ref{app:submask}, distinct from the polynomial degree $d$ and anchor $R_n$ of Sections~\ref{sec:intro} and~\ref{sec:exact-lower}).
Thus $R \le d < 2R \le J$ (so $r + 1 \le j$) and $a - C = 2J - 2d$.
Each window $[aN, (a+1)N]$ splits naturally at the offset $b = d = K - a < J \le N/4$: advancing by $d$ steps completes the Frobenius power $(x+1)^d (x+1)^a = (x+1)^K = x^K + 1$, while simultaneously collapsing the low error block $E_{K - d,\, 2J - 2d}(x)$ into a pure binomial $1 + x^{2J - 2R}$ independent of $d$ across the entire dyadic interval $[R, 2R)$ (see~\eqref{eq:master-eblock} below).
Corollary~\ref{cor:hblock-2mon} describes the products $(x+1)^d H_{a,m,B}$ for $B=C,C-1$ and, when $d>R$, also $B=C-2$. These are binomials before truncation. Lemma~\ref{lem:window-step} shows how much of each survives and why the remaining degree calculation needs only three or four terms.

\begin{theorem}[Master Error-Block Identity; \lean{EBlock\_decomp}, \lean{EBlock\_mul\_pow\_d}]
\label{thm:master-eblock}
For all $r, j, k, d \in \N$ with $r + 1 \le j$, $j + 2 \le k$, and $2^r \le d < 2\cdot 2^r$ (putting $K = 2^k$, $J = 2^j$, $R = 2^r$),
\begin{equation}
\label{eq:master-eblock}
  (x+1)^d \, E_{K - d,\, 2J - 2d}(x) = 1 + x^{2J - 2R}.
\end{equation}
\end{theorem}

\begin{proof}
We first establish the uniform decomposition (\lean{EBlock\_decomp})
\begin{equation}
\label{eq:eblock-decomp}
  E_{K - d,\, 2J - 2d}(x)
  = (x+1)^{J - d}
    + x^J \Bigl(\bigl((x+1)^{J - 2R} + x^{J - 2R}\bigr)(x+1)^{2R - d}\Bigr).
\end{equation}
Write $K - d = (2^{k-j} - 1)J + (J - d)$ and $J - d = (2^{j - r - 1} - 1)\cdot 2R + (2R - d)$, and rewrite the bracketed factor on the right-hand side of~\eqref{eq:eblock-decomp} as $(x+1)^{J - d} + x^{J - 2R}(x+1)^{2R - d}$.
Comparing $[x^v]$ on both sides via Lucas's theorem~\eqref{eq:lucas} and blockwise submask splitting (\lean{submask\_block\_iff}):
\begin{itemize}[leftmargin=2em]
  \item For $0 \le v < J$: blockwise submask splitting at $J$ yields $v \submask (K - d) \iff v \submask (J - d)$. Whenever $v \submask (J - d)$, we automatically have $v \le J - d < 2(J - d) = 2J - 2d$ (since $d < J$), so the left-hand condition ``$v < 2J - 2d$ and $v \submask (K - d)$'' is equivalent to $v \submask (J - d)$, matching $[x^v](x+1)^{J - d}$ (while the shifted term $x^J(\cdots)$ vanishes for $v < J$).
  \item For $J \le v < 2J$: set $w := v - J \in [0, J)$. Because $1 \submask (2^{k-j} - 1)$ (as $k - j \ge 2$), $v \submask (K - d) \iff w \submask (J - d)$.
  If $w < J - 2R$ (which forces $2R < J$, hence $4R \le J$) and $w \submask (J - d)$, then $\lfloor w / (2R) \rfloor \le (J - 4R)/(2R)$ and $w \bmod 2R \le 2R - d$, so $w \le (J - 4R) + (2R - d) = J - 2R - d < J - 2d$, i.e., $v < 2J - 2d$; thus both sides equal $\mathbf{1}_{w \submask (J - d)}$.
  If $J - 2R \le w < J$, then $v \ge 2J - 2R \ge 2J - 2d$, so the left-hand side is $0$; on the right-hand side, writing $w = (2^{j-r-1} - 1)2R + (w - (J - 2R))$ shows $w \submask (J - d) \iff (w - (J - 2R)) \submask (2R - d)$, so the two right-hand terms cancel identically modulo~$2$.
  \item For $v \ge 2J$: both sides vanish identically.
\end{itemize}
This proves~\eqref{eq:eblock-decomp}.
Now multiply~\eqref{eq:eblock-decomp} by $(x+1)^d$.
The first term becomes $(x+1)^J = x^J + 1$.
In the second term, $(x+1)^d (x+1)^{2R - d} = (x+1)^{2R} = x^{2R} + 1$, so
\begin{align*}
  \bigl((x+1)^{J - 2R} + x^{J - 2R}\bigr)(x+1)^{2R}
  &= (x+1)^J + x^{J - 2R}(x^{2R} + 1)\\
  &= (x^J + 1) + (x^J + x^{J - 2R})
   = 1 + x^{J - 2R}.
\end{align*}
Hence $(x+1)^d E_{K - d,\, 2J - 2d}(x) = (x^J + 1) + x^J(1 + x^{J - 2R}) = 1 + x^{2J - 2R}$.
\end{proof}

\needspace{7\baselineskip}
\begin{corollary}[Exact $2$-monomial block formulas at $b = d$; \lean{HBlock\_mul\_pow\_d\_C}, \lean{HBlock\_mul\_pow\_d\_C\_sub\_one\_eq}, \lean{HBlock\_mul\_pow\_d\_C\_sub\_one\_gt}, \lean{HBlock\_mul\_pow\_d\_C\_sub\_two\_gt}]
\label{cor:hblock-2mon}
Under the hypotheses of Theorem~\ref{thm:master-eblock}, let $a = K - d$, $m = K - J$, and $C = K - 2J + d$. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item For all $R \le d < 2R$,
  \[
    (x+1)^d H_{a, m, C}(x) = x^{2d - 2R} + x^{K - 2J + 2d}.
  \]
  \item If $d = R$, then
  \[
    (x+1)^R H_{a, m, C - 1}(x) = x^{R - 1} + x^{K - 2J + 2R - 1}.
  \]
  \item If $R < d < 2R$, then
  \begin{align*}
    (x+1)^d H_{a, m, C - 1}(x) &= x^{2d - 2R - 1} + x^{K - 2J + 2d - 1},\\
    (x+1)^d H_{a, m, C - 2}(x) &= x^{2d - 2R - 2} + x^{K - 2J + 2d - 2}.
  \end{align*}
\end{enumerate}
\end{corollary}

\begin{proof}
Since $K \ge 4J$, $J \ge 2R \ge 2$, and $R \le d < 2R \le J$, we have $C = K - 2J + d \ge 2J + 1 \ge 5$ (so $0 < C - 2 < C$), $m - C = J - d > 0$, and $a - C = 2J - 2d > 0$; thus Proposition~\ref{prop:blocks}(iii) applies to every block index $B \in \{C, C - 1, C - 2\}$.
For (i), multiply by $x^{2J - 2d} = x^{a - C}$ and apply Proposition~\ref{prop:blocks}(iii) and Theorem~\ref{thm:master-eblock}:
\[
  x^{2J - 2d}(x+1)^d H_{a,m,C}
  = (x+1)^d\bigl((x+1)^a + E_{a, 2J - 2d}\bigr)
  = (x^K + 1) + (1 + x^{2J - 2R})
  = x^{2J - 2R} + x^K.
\]
Since $d \ge R$ gives $2J - 2d \le 2J - 2R < K$, dividing by $x^{2J - 2d}$ leaves nonnegative exponents and yields~(i).
For (ii) and (iii), we have $E_{a, L+1} = E_{a, L} + \mathbf{1}_{L \submask a}\, x^L$ (\lean{EBlock\_succ}).
By Lemma~\ref{lem:app-LC} in Appendix~\ref{app:submask}, $(2J - 2d) \submask (K - d) \iff d = R$ (\lean{submask\_L\_C\_iff}), and when $d > R$ also $(2J - 2d + 1) \not\submask (K - d)$ (\lean{not\_submask\_L\_C\_succ}).
Thus when $d = R$, we have $E_{a, 2J - 2R + 1} = E_{a, 2J - 2R} + x^{2J - 2R}$; multiplying $x^{2J - 2R + 1} H_{a,m,C-1} = (x+1)^a + E_{a, 2J - 2R + 1}$ by $(x+1)^R$ produces an extra term $(x+1)^R x^{2J - 2R} = x^{2J - R} + x^{2J - 2R}$ that cancels $x^{2J - 2R}$ and leaves $x^{2J - R} + x^K$; since $R \ge 1$ gives $2J - 2R + 1 \le 2J - R < K$, dividing by $x^{2J - 2R + 1}$ yields~(ii).
When $d > R$ (so $d \ge R + 1$), both $E_{a, 2J - 2d + 1}$ and $E_{a, 2J - 2d + 2}$ coincide with $E_{a, 2J - 2d}$, and $2J - 2d + 1 < 2J - 2d + 2 \le 2J - 2R < K$, so dividing $x^{2J - 2R} + x^K$ by $x^{2J - 2d + 1}$ and $x^{2J - 2d + 2}$ yields~(iii).
\end{proof}

\subsection{Deficit function and Phase~1 \texorpdfstring{($b = 0 \to d$)}{(b = 0 to d)}}

Across the tail windows $a \in [m + 1, K - 1]$, the degree at the window boundary $t = aN$ does not always sit at the full block-aligned value $CN + C$: whenever the preceding tail window had $d_{\mathrm{prev}} = d + 1$ strictly inside a dyadic interval $(R, 2R)$ (which occurs precisely for $R \le d < 2R - 1$, hence $R \ge 2$), Phase~2 of that preceding window terminated on a degree plateau, leaving a shortfall measured by the \emph{deficit function} $\delta\colon \N \to \N$ (\lean{deficit}), defined by $\delta(0) := 0$ and, for $d \ge 1$ with $R = 2^{\lfloor \log_2 d \rfloor}$,
\[
  \delta(d) := \begin{cases}
    0 & \text{if } d = 2R - 1,\\
    2R - d & \text{if } R \le d < 2R - 1.
  \end{cases}
\]
Observe that $\delta(2^r - 1) = 0$ for all $r \ge 0$ (\lean{deficit\_pred\_of\_eq}) and $\delta(d - 1) = 2R - d + 1$ whenever $R < d < 2R$ (\lean{deficit\_pred\_of\_gt}).
In particular, $\delta(d)$ vanishes at the start of every dyadic band ($d = 2R - 1$): at the very first tail window $a = m + 1$ ($d = J - 1$) this matches the Block-Zero endpoint of Theorem~\ref{thm:blockzero}(ii), while for every subsequent dyadic band ($d = 2R - 1 < J - 1$) Phase~2 of the preceding window had $d_{\mathrm{prev}} = 2R$, a power of~$2$, which resets the deficit to $\delta(2R - 1) = 0$.

\begin{lemma}[Phase~1 Drop; \lean{phase1\_drop\_to\_d}]
\label{lem:phase1}
Let $1 \le j$, $j + 2 \le k \le n$, put $N = 2^n$, $K = 2^k$, $J = 2^j$, $m = K - J$, and let $m + 1 \le a < K$, $d = K - a$, $r=\lfloor\log_2d\rfloor$, $R = 2^r$, and $C = 2m - a = K - 2J + d$.
Suppose that
\[
  \deg\bigl(S_3^{[aN]}(Q(n, m))\bigr) = CN + C - \delta(d).
\]
Then
\[
  \deg\bigl(S_3^{[aN + d]}(Q(n, m))\bigr) = CN + 2(d - R).
\]
\end{lemma}

\begin{proof}
Observe that for every $0 \le b \le d$, $\deg\bigl((x+1)^b H_{a, m, C-1}\bigr) \le b + (C - 1) \le d + (K - 2J + d - 1) = K - 2J + 2d - 1 < K \le N$ (as $d < J$), so block $C - 1$ never spills into block $C$ across $0 \le b \le d$.
Moreover $C < m < N$ and $a - C = 2J - 2d > 0$, so Proposition~\ref{prop:blocks}(ii)--(iii) gives, for every $0 \le b \le d$ and $0 \le u < N$,
\[
  [x^{CN + u}]\bigl((x+1)^{aN + b} Q(n, m)\bigr)
  = [x^u]\bigl((x+1)^b H_{a,m,C}\bigr)
  = [x^{u + 2J - 2d}]\bigl((x+1)^{a+b} + (x+1)^b E_{a, 2J - 2d}\bigr).
\]
By definition every term of $E_{a, 2J - 2d}$ has degree strictly below $2J - 2d$, so every term of $(x+1)^b E_{a, 2J - 2d}$ has degree strictly below $2J - 2d + b$.
Hence for $b \in \{0, 1\}$ and every integer $u$ with $b \le u < N$,
\[
  [x^{CN + u}]\bigl((x+1)^{aN + b} Q(n, m)\bigr)
  = [x^{u + 2J - 2d}](x+1)^{a + b}
  = \mathbf{1}_{(u + 2J - 2d) \submask (a + b)}.
\]
Furthermore, since $r + 1 \le j$ and $j + 2 \le k$ give $r + 2 < k$, for any integer $q \in [1, 2R - 1]$ and $0 \le s \le 2R - q$, Lemma~\ref{lem:app-phase1} in Appendix~\ref{app:submask} (\lean{submask\_phase1\_iff}) yields
\[
  \bigl((K - 2R) - s\bigr) \submask \bigl((K - 2R) + q\bigr)
  \iff s = 0 \text{ or } s = 2R - q.
\]
We split into two cases (noting that in the gap tests below, $u \ge C - 2R = K - 2J + d - 2R \ge 2J - R \ge 3R \ge 3 > b$---using $K \ge 4J$, $J \ge 2R$, $d \ge R$, and $b \in \{0, 1\}$---and $u < C < N$):
\begin{itemize}[leftmargin=2em]
  \item \emph{Case 1: $d = 2R - 1$ ($\delta(d) = 0$).} Here $a = K - d$ is odd, so $(a - 1) \submask a$, meaning $[x^{CN + C - 1}]\bigl((x+1)^{aN} Q\bigr) = 1$.
  A gap jump of length $1$ reaches $aN + 1$ with $S_3^{[aN + 1]}(Q) = \trunc{(x+1)^{aN + 1} Q}{CN + C - 1}$.
  If $R = 1$ (so $d = 1$), we are already at $aN + d$.
  If $R \ge 2$, then $a + 1 = (K - 2R) + 2$ and $(C - 1 - s) + (2J - 2d) = (K - 2R) - s$; taking $q = 2 < 2R$ above shows that for $0 \le s \le d - 1 = 2R - 2$, $[x^{CN + C - 1 - s}]\bigl((x+1)^{aN + 1} Q\bigr) = 1$ iff $s \in \{0, d - 1\}$.
  In particular, the $s = 0$ coefficient is nonzero, so $\deg(S_3^{[aN + 1]}(Q)) = CN + C - 1$ with next nonzero term at $CN + C - d$; a gap jump of length $d - 1$ therefore reaches $aN + d$ with truncation bound $CN + C - 2$.
  \item \emph{Case 2: $R \le d < 2R - 1$ ($\delta(d) = 2R - d \ge 2$).} Here $a = (K - 2R) + (2R - d)$ and $(C - \delta(d) - s) + (2J - 2d) = (K - 2R) - s$.
  Taking $q = 2R - d \in [2, R]$ gives, for $0\le s\le d$, $[x^{CN + C - \delta(d) - s}]\bigl((x+1)^{aN} Q\bigr) = 1$ iff $s \in \{0, d\}$, yielding a single direct gap jump of length $d$ from $aN$ to $aN + d$ with truncation bound $CN + C - \delta(d) - 1$.
\end{itemize}
In both cases, $S_3^{[aN + d]}(Q(n, m)) = \trunc{(x+1)^{aN+d} Q(n, m)}{M}$ for an upper bound $M$ satisfying $CN + 2(d - R) \le M < CN + (K - 2J + 2d)$: indeed, $M - (CN + 2(d - R))$ equals $C - 1 = K - 2J > 0$ in Case~1 with $R = 1$, equals $C - 2 - 2(d - R) = K - 2J - 1 > 0$ in Case~1 with $R \ge 2$, and equals $C - \delta(d) - 1 - 2(d - R) = K - 2J - 1 > 0$ in Case~2, while $M < CN + C < CN + (K - 2J + 2d)$.
At $b = d$, block $C - 1$ again does not spill into block $C$ by the uniform bound above, and $2d - 2R < K - 2J + 2d \le K - 2 < N$ ensures the two monomials of $(x+1)^d H_{a, m, C}$ are distinct and both lie inside block $C$.
By Proposition~\ref{prop:blocks}(ii) and Corollary~\ref{cor:hblock-2mon}(i), inside block $C$ the polynomial $(x+1)^{aN + d} Q(n, m)$ has nonzero coefficients precisely at $CN + (2d - 2R)$ and $CN + (K - 2J + 2d)$; hence truncation at $M$ yields exact degree $CN + 2(d - R)$.
\end{proof}

\subsection{Explicit \texorpdfstring{$3$-monomial and $4$-monomial $S_3$}{3-monomial and 4-monomial S3}-trajectories}

Under the degree hypothesis of Lemma~\ref{lem:window-step}, only the lower term from block $C$ survives at $t=aN+d$. We will show that the iterate agrees above a cutoff $L$ with a shifted trinomial ($d=R$) or a shifted four-term polynomial ($d>R$).
We compute the degrees needed to justify this reduction via Theorem~\ref{thm:low-inv}.

\begin{theorem}[$3$-Monomial Trajectory ($d = R$); \lean{G0\_jump1\_to\_jump3}, \lean{three\_monomial\_trajectory}]
\label{thm:3mon}
Let $r,j,k,n\in\N$ satisfy $r + 1 \le j$, $j + 2 \le k$, $k \le n$, and put $N = 2^n$, $K = 2^k$, $J = 2^j$, $R = 2^r$.
Set
\[
  G_0(x) := x^{N - R + 1} + x^{K - 2J + R} + 1 \in \F_2[x].
\]
Then $\deg\bigl(S_3^{[N - R]}(G_0)\bigr) = K - 2J$.
\end{theorem}

\begin{proof}
Write $e_1 := N - R + 1$, $e_2 := K - 2J + R$, and $H_0 := x^{e_2} + 1$, so $G_0 = x^{e_1} + H_0$.
Note that whenever a truncation bound $D$ satisfies $D < e_1$, every term of $(x+1)^t x^{e_1}$ has degree $\ge e_1 > D$, so $\trunc{(x+1)^t G_0}{D} = \trunc{(x+1)^t H_0}{D}$ (\lean{trunc\_mul\_add\_X\_pow\_of\_lt}).
We track the trajectory of $G_0$ through three exact gap jumps (\lean{G0\_jump1\_to\_jump3}):
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item \emph{Jump~1 ($0 \to t_1 := N - K + 2J - 2R + 1$):} By Lemma~\ref{lem:gap-jump}(iii) with gap $e_1 - e_2 = t_1$, $S_3^{[t_1]}(G_0) = \trunc{(x+1)^{t_1} H_0}{N - R}$.
  For $v \in [N - 3R + 1, N - R]$, the term $(x+1)^{t_1}$ vanishes since $(N - 3R + 1) - t_1 = K - 2J - R \ge 3R > 0$, while by Lemma~\ref{lem:app-jumps}(i) in Appendix~\ref{app:submask} (\lean{submask\_jump1\_iff}) we have $[x^{v - e_2}](x+1)^{t_1} = 1$ iff $v \in \{N - R,\, N - 3R + 1\}$.
  Hence $\deg(S_3^{[t_1]}(G_0)) = N - R$ with next term at $N - 3R + 1$.
  \item \emph{Jump~2 ($t_1 \to t_2 := N - K + 2J$, gap $\Delta = 2R - 1$):} We get $S_3^{[t_2]}(G_0) = \trunc{(x+1)^{t_2} H_0}{N - R - 1}$.
  For $v \in [t_2, N - R - 1]$, $(x+1)^{t_2}$ contributes only at $v = t_2$.
  For the term $x^{e_2}(x+1)^{t_2}$, if $v < e_2$ (which occurs on $[t_2, e_2 - 1]$ when $K = N$) its coefficient vanishes identically; if $v \ge e_2$, then $u := v - e_2 \in \N$ satisfies $u + K - 2J = v - R \ge t_2 - R = N - K + 2J - R > N - K$ and $u \le (N - R - 1) - e_2 = N - K + 2J - 2R - 1 < N - K + 2J$, so Lemma~\ref{lem:app-jumps}(ii) (\lean{submask\_jump2\_iff}) shows $[x^v](x^{e_2}(x+1)^{t_2}) = 1 \iff u = N - K \iff v = N - 2J + R$.
  Since $t_2<N-2J+R\le N-R-1$ by $K\ge4J$ and $J\ge2R$, $\deg(S_3^{[t_2]}(G_0)) = N - 2J + R$ with next term at $t_2$.
  \item \emph{Jump~3 ($t_2 \to t_3 := N - 2J + R$, gap $\Delta = K - 4J + R$):} We reach
  \[
    S_3^{[t_3]}(G_0) = \trunc{(x+1)^{t_3} H_0}{t_3 - 1}.
  \]
  In the interval $[N - 4J + 2R, t_3 - 1]$, Lemma~\ref{lem:app-jumps}(iii) (with $s = r$; \lean{submask\_top\_2J\_iff}) gives $[x^v](x+1)^{t_3} = 1$ iff $v = N - 2J$.
\end{enumerate}
We now split into two cases:
\begin{itemize}[leftmargin=2em]
  \item \emph{Subcase $K = N$:} Then $e_2 = N - 2J + R = t_3$, so $x^{e_2}(x+1)^{t_3}$ vanishes on $[0, t_3 - 1]$.
  Hence $\deg(S_3^{[t_3]}(G_0)) = N - 2J$ with all coefficients in $(N - 4J + 2R - 1, N - 2J)$ equal to $0$.
  Since $(N - R) - t_3 = 2J - 2R < 2J - 2R + 1\le N-2J$, Corollary~\ref{cor:gap-stay} (\lean{S3\_gap\_stay\_of\_coeff}) keeps the degree constant at $N - 2J = K - 2J$ through step $N - R$.
  \item \emph{Subcase $K < N$:} Here $2K \le N$ and $t_3 = (N - K) + e_2$.
  In $[N - 4J + 2R, t_3 - 1]$, the term $x^{e_2}(x+1)^{t_3}$ contributes a unique $1$-bit at $v = N - 4J + 2R$: by Lemma~\ref{lem:app-top-block} in Appendix~\ref{app:submask} (with $(\ell, B) = (k, e_2)$), $v - e_2 = (N - 2K) + e_2 \submask (N - K) + e_2$ (\lean{submask\_second\_top\_block}) and no larger $u < N - K$ is a submask of $t_3$ (\lean{submask\_lt\_top\_block\_le}).
  A fourth gap jump of length $\Delta = 2J - 2R$ reaches $t_3 + (2J - 2R) = N - R$, giving $S_3^{[N - R]}(G_0) = \trunc{(x+1)^{N - R} H_0}{N - 2J - 1}$.
  Setting $c := (K - 2J)/R + 1$ so that $cR = e_2$, the geometric identity~\eqref{eq:geom} gives
  \[
    (x+1)^{N - R}(1 + x^{cR}) = (1 + x^N) \sum_{i=0}^{c - 1} x^{iR}.
  \]
  Since $(c - 1)R = K - 2J < N - 2J - 1 < N$, truncating at $N - 2J - 1$ kills $x^N \sum_{i < c} x^{iR}$ and preserves $\sum_{i < c} x^{iR}$ intact, leaving exact degree $(c - 1)R = K - 2J$. \qedhere
\end{itemize}
\end{proof}

\begin{theorem}[$4$-Monomial Trajectory ($d > R$); \lean{G1\_jump1\_to\_jump3}, \lean{G1\_geom\_23}, \lean{G1\_step\_t4\_to\_t5}, \lean{G1\_reach\_t5}, \lean{four\_monomial\_trajectory}]
\label{thm:4mon}
Let $1 \le r$, $r + 1 \le j$, $j + 2 \le k$, $k \le n$, and put $N = 2^n$, $K = 2^k$, $J = 2^j$, $R = 2^r$.
Set
\[
  G_1(x) := x^{2N - K + 2J - 2R + 2} + x^{N + 1} + x^{N - K + 2J - 2R + 1} + 1 \in \F_2[x].
\]
Then for every integer $t$ with $N - 2R + 1 \le t \le N - R - 1$,
\[
  \deg\bigl(S_3^{[t]}(G_1)\bigr) = N - 2R.
\]
\end{theorem}

\begin{proof}
Let $e_1 := 2N - K + 2J - 2R + 2$, $e_2 := N + 1$, $e_3 := N - K + 2J - 2R + 1$, and $H_1 := x^{e_2} + x^{e_3} + 1$, so $G_1 = x^{e_1} + H_1$ (note $G_1 = (x^{N+1} + 1)(x^{e_3} + 1)$).
Notice that $e_2 - e_3 = K - 2J + 2R = c_g \cdot 2R$ where $c_g := (K - 2J)/(2R) + 1 \ge 2$.
Hence~\eqref{eq:geom} applied to $2R = 2^{r+1}$ yields (\lean{G1\_geom\_23}):
\begin{equation}
\label{eq:g1-geom}
  (x+1)^{N - 2R}(x^{e_2} + x^{e_3}) = x^{e_3}(1 + x^N) W(x),
  \qquad
  W(x) := \sum_{i=0}^{c_g - 1} x^{i \cdot 2R}.
\end{equation}
We first run three gap jumps (\lean{G1\_jump1\_to\_jump3}):
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item \emph{Jump~1 ($0 \to t_1 := N - K + 2J - 2R + 1$, gap $e_1 - e_2 = t_1$):} We get $S_3^{[t_1]}(G_1) = \trunc{(x+1)^{t_1} H_1}{e_1 - 1}$.
  Setting $D_1 := 2N - K + 2J - 2R + 1$, we have $(D_1 - (2R - 1)) - (e_3 + t_1) = K - 2J > 0$ (and $t_1 < e_3 + t_1$), so both $x^{e_3}(x+1)^{t_1}$ and $(x+1)^{t_1}$ vanish identically on $[D_1 - (2R - 1),\, D_1]$; applying Lemma~\ref{lem:app-jumps}(i) (\lean{submask\_jump1\_iff}) to $x^{e_2}(x+1)^{t_1}$ therefore shows that the top two terms are at $D_1$ and $D_1 - (2R - 1)$.
  \item \emph{Jump~2 ($t_1 \to t_2 := N - K + 2J$, gap $2R - 1$):} Consider $v \in [t_2 + e_3,\, D_1 - 1]$ in $\trunc{(x+1)^{t_2} H_1}{D_1 - 1}$.
  Here $(x+1)^{t_2}$ vanishes (since $t_2 < t_2 + e_3$) and $x^{e_3}(x+1)^{t_2}$ contributes only its leading term at $v = t_2 + e_3$.
  For $x^{e_2}(x+1)^{t_2}$, if $v < e_2$ (which occurs on $[t_2 + e_3,\, e_2 - 1]$ when $K = N$) its coefficient vanishes identically; if $v \ge e_2$, then $u := v - e_2 \in \N$ satisfies $u + K - 2J \ge (t_2 + e_3) - (N + 1) + K - 2J = N - K + 2J - 2R > N - K$ and $u \le (D_1 - 1) - e_2 = N - K + 2J - 2R - 1 < N - K + 2J$, so Lemma~\ref{lem:app-jumps}(ii) (\lean{submask\_jump2\_iff}) shows $[x^v](x^{e_2}(x+1)^{t_2}) = 1 \iff u = N - K \iff v = D_2 := 2N - K + 1$.
  Since $D_2-(t_2+e_3)=K-4J+2R>0$ and $D_1-1-D_2=2J-2R-1\ge0$, the top two terms lie at $D_2$ and $t_2 + e_3$.
  \item \emph{Jump~3 ($t_2 \to t_3 := N - 2J + 2R$, gap $K - 4J + 2R$):} We arrive at
  \[
    S_3^{[t_3]}(G_1) = \trunc{(x+1)^{t_3} H_1}{2N - K}.
  \]
\end{enumerate}
\needspace{5\baselineskip}
Next we show that $S_3^{[t_5]}(G_1) = \trunc{(x+1)^{t_5} H_1}{N - 2R}$ at $t_5 := N - 2R + 1$ (\lean{G1\_reach\_t5}):
\begin{itemize}[leftmargin=2em]
  \item \emph{Step helper ($t_4 := N - 2R \to t_5 = N - 2R + 1$; \lean{G1\_step\_t4\_to\_t5}):} Whenever $S_3^{[t_4]}(G_1) = \trunc{(x+1)^{t_4} H_1}{M}$ with $t_5 \le M < e_3 + N$, identity~\eqref{eq:g1-geom} gives $(x+1)^{t_4} H_1 = x^{e_3} W + x^{e_3 + N} W + (x+1)^{t_4}$.
  The top term of $x^{e_3} W$ has degree $e_3 + (c_g - 1)2R = N - 2R + 1 = t_5$, while $x^{e_3 + N} W$ vanishes on $[0, M]$ and $(x+1)^{t_4}$ has leading term $x^{t_4}$ of degree $N - 2R = t_5 - 1$ (where $x^{e_3} W$ vanishes because $2R \ge 4 > 1$).
  Thus $\deg(S_3^{[t_4]}(G_1)) = t_5$ with a $1$-bit immediately below at $t_5 - 1$, so a gap jump of length $\Delta = 1$ yields $S_3^{[t_5]}(G_1) = \trunc{(x+1)^{t_5} H_1}{N - 2R}$.
  \item \emph{Subcase $2R = J$:} Then $t_3 = N - 2R = t_4$, so the step helper applies directly with $M = 2N - K$, as $t_5\le N\le M$ and $e_3+N-M=2J-2R+1>0$.
  \item \emph{Subcase $2R < J$ (so $4R \le J$) and $K = N$:} Since $e_2 = N + 1 > N$, the term $x^{e_2}(x+1)^{t_3}$ vanishes identically on $[0, N]$, while $(x+1)^{t_3}$ has degree $t_3$ and contributes only its leading term at $t_3$ inside $[t_3, N]$.
  For every $v \in [t_3, N]$, the shifted index $u := v - e_3$ satisfies $N - 4J + 2R < N - 4J + 4R - 1 \le u \le N - 2J + 2R - 1 < N - 2J + 2R$, so Lemma~\ref{lem:app-jumps}(iii) (with $s = r + 1$; \lean{submask\_top\_2J\_iff}) shows $[x^v](x^{e_3}(x+1)^{t_3}) = 1 \iff u = N - 2J \iff v = D_3 := N - 2R + 1 = t_5 > t_3$.
  In particular, $[x^{t_3}](x^{e_3}(x+1)^{t_3}) = 0$ (no characteristic-$2$ cancellation with $(x+1)^{t_3}$ at $t_3$), so the top two terms in $[t_3, N]$ lie at $D_3$ and $t_3$; a single gap jump of length $2J - 4R + 1$ jumps directly from $t_3$ to $t_5$ with truncation bound $D_3 - 1 = N - 2R$.
  \item \emph{Subcase $2R < J$ and $K < N$:} Since $K < N$, we have $t_3 = N - 2J + 2R < 2N - K - 2J + 2R + 1$, so $(x+1)^{t_3}$ vanishes identically on $[2N - K - 2J + 2R + 1,\, 2N - K]$.
  Set $D_3 := 2N - K - 2R + 1$ and $D_3' := D_3 - (2J - 4R) = 2N - K - 2J + 2R + 1 < D_3$.
  For every $v \in [D_3', 2N - K]$, we have $v - e_3 \in [N - 4J + 4R,\, N - 2J + 2R - 1] \subset (N - 4J + 2R,\, N - 2J + 2R)$, so Lemma~\ref{lem:app-jumps}(iii) (with $s = r + 1$; \lean{submask\_top\_2J\_iff}) shows $[x^v](x^{e_3}(x+1)^{t_3}) = 1 \iff v = D_3$ (and in particular it vanishes at $D_3'$); meanwhile $v - e_2 \in [(N - 2K) + (K - 2J + 2R),\, N - K - 1]$, so Lemma~\ref{lem:app-top-block} (with $(\ell, B) = (k,\, K - 2J + 2R)$; \lean{submask\_second\_top\_block}, \lean{submask\_lt\_top\_block\_le}) shows $[x^v](x^{e_2}(x+1)^{t_3}) = 1 \iff v = D_3'$ (and in particular it vanishes at $D_3$).
  Hence the two terms do not cancel modulo~$2$ and the top two terms in $[D_3', 2N - K]$ are $D_3$ and $D_3'$; a jump of length $2J - 4R$ reaches $t_4 = N - 2R$ with bound $D_3 - 1 \in [t_5, e_3 + N)$, and the step helper completes the step to $t_5$.
\end{itemize}
Finally, at $t_5 = N - 2R + 1$, multiplying~\eqref{eq:g1-geom} by $(x+1)$ gives
\[
  (x+1)^{t_5} H_1 = (x+1) x^{e_3} W + (x+1) x^{e_3 + N} W + (x+1)^{t_5}.
\]
Inside $(N - 4R + 2,\, N - 2R]$:
the second term vanishes since $e_3 + N > N - 2R$;
the first term $(x+1)x^{e_3} W$ vanishes because the two highest exponents of $x^{e_3} W$ are $N - 2R + 1$ and $N - 4R + 1$ (so $(x+1)x^{e_3} W$ is supported only at $N - 2R + 2, N - 2R + 1$ and at $\le N - 4R + 2$);
and since $t_5 = (2^{n - r - 1} - 1)\cdot 2R + 1$, Lemma~\ref{lem:app-basic}(iii) (with $(c, p) = (2^{n-r-1} - 1,\, r + 1)$; \lean{submask\_mul\_two\_pow\_add\_one\_mod}) forces any submask $v \submask t_5$ to satisfy $v \bmod 2R \in \{0, 1\}$. Conversely, $N-2R\submask t_5$ since $t_5$ is obtained from the even integer $N-2R$ by setting bit zero. Thus the unique $1$-bit of $(x+1)^{t_5}$ in $(N - 4R + 2,\, N - 2R]$ is at $v = N - 2R$.
Therefore $\deg(S_3^{[t_5]}(G_1)) = N - 2R$ with gap parameter $\Delta = 2R - 2$ (all $2R - 3$ coefficients in $(N - 4R + 2,\, N - 2R)$ vanish).
Applying Corollary~\ref{cor:gap-stay} (\lean{S3\_gap\_stay\_of\_coeff}) for $0\le t - t_5 \le R-2 < 2R - 2\le N-2R$ (which covers all $t \in [N - 2R + 1,\, N - R - 1]$ since $R \ge 2$) proves $\deg(S_3^{[t]}(G_1)) = N - 2R$.
\end{proof}

\needspace{8\baselineskip}
\subsection{Single-window step and the Tail-Window Collapse Theorem}

\begin{lemma}[Single-Window Step; \lean{tail\_window\_phase2\_eq}, \lean{tail\_window\_phase2\_gt}, \lean{tail\_window\_step}]
\label{lem:window-step}
For $1 \le j$, $j + 2 \le k \le n$, and $m + 1 \le a < K$ (with $N = 2^n$, $K = 2^k$, $J = 2^j$, and $m = K - J$), if
\[
  \deg\bigl(S_3^{[aN]}(Q(n, m))\bigr) = (2m - a)N + (2m - a) - \delta(K - a),
\]
then
\[
  \deg\bigl(S_3^{[(a + 1)N]}(Q(n, m))\bigr) = (2m - a - 1)N + (2m - a - 1) - \delta(K - a - 1).
\]
\end{lemma}

\begin{proof}
Put $d := K - a$, $r := \lfloor \log_2 d \rfloor$, $R := 2^r$, $C := 2m - a = K - 2J + d$, and $f_1 := S_3^{[aN + d]}(Q(n, m))$.
By Lemma~\ref{lem:phase1}, $\deg f_1 = CN + 2(d - R)$, and $S_3^{[(a+1)N]}(Q(n, m)) = S_3^{[N - d]}(f_1)$.
Notice that for every block $B \le m$, $\deg\bigl((x+1)^d H_{a,m,B}\bigr) \le B + d \le m + (J - 1) = K - 1 < N$, so no block $B \le m$ spills into block $B + 1$.

\emph{Case~1: $d = R$.}
Here $\deg f_1 = CN$. Set $s_0 := (C - 1)N + R - 1$, $g := x^{s_0} G_0$ (with $G_0$ from Theorem~\ref{thm:3mon}), and $L := (C - 2)N + (C - 2) + R$.
Expanding $g = x^{CN} + x^{(C-1)N + (K - 2J + 2R - 1)} + x^{(C-1)N + (R - 1)}$ and comparing coefficients above $L$ against $f_1 = \trunc{(x+1)^{aN + R} Q(n, m)}{CN}$ via Proposition~\ref{prop:blocks}(ii) and Corollary~\ref{cor:hblock-2mon}(i)--(ii), we see that $[x^v]f_1 = [x^v]g$ for all $v > L$ (block $C - 2$ has degree $\le (C - 2) + R$, so its terms lie at $\le L$, and block $C - 3$ does not spill into block $C - 2$ since $B + R < N$ for all $B \le m$).
By Lemma~\ref{lem:shift-collapse}(i) and Theorem~\ref{thm:3mon} (noting $S_3^{[N - R]}(G_0) \neq 0$ since $K - 2J > 0$),
\[
  \deg\bigl(S_3^{[N - R]}(g)\bigr) = s_0 + (K - 2J) = (C - 1)N + (C - 1).
\]
Since $L + (N - R) = (C - 1)N + (C - 2) < \deg(S_3^{[N - R]}(g))$, Low-Term Invariance (Theorem~\ref{thm:low-inv}) gives $\deg(S_3^{[N - R]}(f_1)) = (C - 1)N + (C - 1) = (C - 1)N + (C - 1) - \delta(R - 1)$, as $\delta(R - 1) = 0$.

\emph{Case~2: $R < d < 2R$ (so $r \ge 1$).}
Here $\deg f_1 = CN + 2(d - R)$. Set $s_1 := (C - 2)N + K - 2J + 2d - 2$, $g := x^{s_1} G_1$ (with $G_1$ from Theorem~\ref{thm:4mon}), and $L := (C - 2)N + (2d - 2R - 2)$.
Expanding $g$ gives the four terms
\[
  x^{CN + 2(d - R)}
  + x^{(C - 1)N + (K - 2J + 2d - 1)}
  + x^{(C - 1)N + (2d - 2R - 1)}
  + x^{(C - 2)N + (K - 2J + 2d - 2)},
\]
which by Proposition~\ref{prop:blocks}(ii) and Corollary~\ref{cor:hblock-2mon}(i),(iii) agree with $f_1 = \trunc{(x+1)^{aN + d} Q(n, m)}{CN + 2(d - R)}$ for all $v > L$ (the lower monomial of block $C - 2$ sits at degree $L$, and block $C - 3$ does not spill into block $C - 2$).
Since $N - 2R + 1 \le N - d \le N - R - 1$, Lemma~\ref{lem:shift-collapse}(i) and Theorem~\ref{thm:4mon} (noting $S_3^{[N - d]}(G_1) \neq 0$ since $N - 2R > 0$) yield
\[
  \deg\bigl(S_3^{[N - d]}(g)\bigr) = s_1 + (N - 2R) = (C - 1)N + (C - 1) - (2R - d + 1).
\]
Since $L + (N - d) = (C - 1)N - (2R - d + 2) < (C - 1)N \le (C - 1)N + (C - 1) - (2R - d + 1)$ (using $2R - d + 1 < 2R \le J < C - 1$, as $C = K - 2J + d \ge 2J + d$), applying Theorem~\ref{thm:low-inv} and $\delta(d - 1) = 2R - d + 1$ completes the proof.
\end{proof}

\begin{theorem}[Tail-Window Collapse Theorem; \lean{tail\_window\_collapse}]
\label{thm:tail-collapse}
For all integers $1 \le j$, $j + 2 \le k$, and $k \le n$,
\[
  S_3^{[2^{n+k}]}\bigl(Q(n, 2^k - 2^j)\bigr) = Q(n, 2^k - 2^{j+1}).
\]
\end{theorem}

\begin{proof}
Set $m = K - J = 2^k - 2^j$.
At $a = m + 1$, Theorem~\ref{thm:blockzero}(ii) gives $\deg(S_3^{[(m+1)N]}(Q(n, m))) = (m - 1)(N + 1) = (2m - (m + 1))N + (2m - (m + 1)) - \delta(J - 1)$, since $\delta(J - 1) = 0$.
Iterating Lemma~\ref{lem:window-step} for $J - 1$ windows from $a = m + 1$ to $a = K$ yields
\[
  \deg\bigl(S_3^{[KN]}(Q(n, m))\bigr) = (2m - K)(N + 1) - \delta(0) = (K - 2J)(N + 1).
\]
Because $KN = 2^{n+k}$ and $\deg Q(n, m) = mN + m < mN + JN = KN$, Period-Power Collapse (Lemma~\ref{lem:shift-collapse}(ii)) gives
\[
  S_3^{[2^{n+k}]}\bigl(Q(n, 2^k - 2^j)\bigr)
  = \trunc{Q(n, 2^k - 2^j)}{(2^k - 2^{j+1})(2^n + 1)}
  = Q(n, 2^k - 2^{j+1}). \qedhere
\]
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  scale=0.96, transform shape,
  box/.style={draw=black!80, rounded corners=2pt, align=center, font=\scriptsize, inner sep=3.2pt, fill=blue!4},
  sbox/.style={draw=black!80, rounded corners=2pt, align=center, font=\scriptsize, inner sep=3pt, fill=orange!7, minimum width=3.55cm},
  arr/.style={-{Stealth[length=4.5pt]}, thick, draw=black!75},
  lbl/.style={font=\scriptsize, align=center}
]
  \node[font=\small\bfseries, anchor=west] at (0, 2.75) {(a) Single-window reduction ($a \to a + 1$, offset $d = 2^k - a$, $C = 2m - a$)};

  \node[box, anchor=west] (p0) at (0, 1.05)
    {$t = aN$\\$\deg = CN + C - \delta(d)$};
  \node[box, right=1.28cm of p0] (p1)
    {$t = aN + d$\\$\deg = CN + 2(d - R)$\\[-1pt]only the lower term\\of block $C$ remains};

  \coordinate (split) at ($(p1.east) + (0.22, 0)$);
  \node[sbox, anchor=west] (g0) at ($(split) + (1.02, 0.78)$)
    {$d = R$: $x^{s_0}G_0$\\$3$ jumps, then stay\\or a fourth jump};
  \node[sbox, anchor=west] (g1) at ($(split) + (1.02, -0.78)$)
    {$d > R$: $x^{s_1}G_1$\\$4$ or $5$ jumps, plateau\\$[N{-}2R{+}1,\,N{-}R{-}1]$};

  \coordinate (merge) at ($(g0.east)!0.5!(g1.east) + (0.22, 0)$);
  \node[box, anchor=west] (p2) at ($(merge) + (1.30, 0)$)
    {$t = (a+1)N$\\$\deg = (C{-}1)N$\\$+ (C{-}1) - \delta(d{-}1)$};

  \draw[arr] (p0) -- node[above, lbl] {Phase~1} node[below, lbl] {$+d$ steps} (p1);
  \draw[thick, draw=black!75] (p1.east) -- (split);
  \draw[arr] (split) |- node[pos=0.73, above, lbl] {$v > L$} (g0.west);
  \draw[arr] (split) |- node[pos=0.75, below, lbl] {$v > L$} (g1.west);
  \draw[thick, draw=black!75] (g0.east) -| (merge);
  \draw[thick, draw=black!75] (g1.east) -| (merge);
  \draw[arr] (merge) -- node[above, lbl] {Phase~2} node[below, lbl] {$+(N{-}d)$} (p2.west);

  \draw[dashed, black!30] (0, -0.82) -- (15.5, -0.82);

  \node[font=\small\bfseries, anchor=west] at (0, -1.30) {(b) Dyadic dual-anchor covering of $d \in [4^n - 1,\, 4^{n+1} - 1)$ via $\padOdd(d, g)$ ($n \ge 2$)};

  \draw[thick, -{Stealth[length=5pt]}] (0.4, -2.45) -- (15.1, -2.45);
  \foreach \x/\lab/\sub in {
    1.2/{$4^n - 1$}/{$\deg P_n$},
    6.8/{$2\cdot 4^n - 2^n - 1$}/{$\deg R_n$},
    13.9/{$4^{n+1} - 1$}/{$\deg P_{n+1}$}
  } {
    \draw[thick] (\x, -2.31) -- (\x, -2.59);
    \node[above, font=\scriptsize] at (\x, -2.29) {\lab};
    \node[below, font=\scriptsize, text=blue!65!black] at (\x, -2.61) {\sub};
  }

  \draw[decorate, decoration={brace, amplitude=5pt, mirror}, thick, blue!70!black]
    (1.25, -3.17) -- (6.75, -3.17)
    node[midway, below=6pt, lbl, text=blue!70!black]
      {$\deg P_n\le d<\deg R_n$\\$f=\padOdd(d,P_n)$\\$\tmin(f, T) \ge (2n-2)d$\\$2\,\tmin(f, T_1) \ge (2n-1)d$};
  \draw[decorate, decoration={brace, amplitude=5pt, mirror}, thick, green!50!black]
    (6.85, -3.17) -- (13.85, -3.17)
    node[midway, below=6pt, lbl, text=green!45!black]
      {$\deg R_n\le d<\deg P_{n+1}$\\$f=\padOdd(d,R_n)$\\$\tmin(f, T) \ge (2n-2)d$\\$2\,\tmin(f, T_1) \ge (2n-1)d$};
\end{tikzpicture}
\caption{(a) A tail window $a \to a + 1$ in Section~\ref{sec:tail}. Both branches use agreement at degrees $v>L$ and Theorem~\ref{thm:low-inv}. The plateau times are relative to $aN+d$. (b) Dyadic coverage of every degree $d \in [4^n - 1,\, 4^{n+1} - 1)$ ($n = \lfloor \log_4(d+1) \rfloor \ge 2$) by the two anchors $P_n$ and $R_n$ in Proposition~\ref{prop:dyadic} (refined for $n \ge 8$ to six subintervals using four intermediate orbit anchors in Proposition~\ref{prop:six-anchor}).}
\label{fig:mechanism}
\end{figure}

\section{Exact Closed-Form Formulas and Super-Linear Lower Bounds}
\label{sec:exact-lower}

\subsection{Proofs of \texorpdfstring{Theorem~\ref{thm:exact}}{Theorem A} and \texorpdfstring{Proposition~\ref{prop:That}}{Proposition 1.3}}

We telescope Corollary~\ref{cor:top-half} and Theorem~\ref{thm:tail-collapse} first over $j$ and then over $k$.

\begin{lemma}[Recurrence in $k$; \lean{tail\_window\_chain}, \lean{S3\_iter\_to\_half}, \lean{stopTime\_S3\_polyQ\_recurrence}]
\label{lem:rec-k}
For all integers $2 \le k \le n$,
\[
  S_3^{[(k-1)\cdot 2^{n+k}]}\bigl(Q(n, 2^k - 1)\bigr) = Q(n, 2^{k-1}),
\]
and consequently
\begin{equation}
\label{eq:rec-k}
  \tmin\bigl(Q(n, 2^k - 1),\, S_3\bigr)
  = (k - 1)\,2^{n+k} + 2^{n+k-1} + \tmin\bigl(Q(n, 2^{k-1} - 1),\, S_3\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Applying Corollary~\ref{cor:top-half}(i) takes $Q(n, 2^k - 1)$ to $Q(n, 2^k - 2)$ in $2^{n+k}$ steps.
Chaining Theorem~\ref{thm:tail-collapse} for $j = 1, 2, \dots, k - 2$ (\lean{tail\_window\_chain}; empty when $k = 2$, where $Q(n, 2^k - 2) = Q(n, 2^{k-1})$ already) adds $(k - 2)2^{n+k}$ steps and lands at $Q(n, 2^k - 2^{k-1}) = Q(n, 2^{k-1})$.
Since $\deg Q(n, 2^{k-1}) = 2^{k-1}(2^n + 1) > 0$, degree antitonicity ensures that $1$ is never visited during the first $(k - 1)2^{n+k}$ steps.
Hence $\tmin(Q(n, 2^k - 1), S_3) = (k - 1)2^{n+k} + \tmin(Q(n, 2^{k-1}), S_3)$, and substituting Corollary~\ref{cor:top-half}(ii) produces~\eqref{eq:rec-k}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:exact}]
We first prove the subtraction-free identity (\lean{stopTime\_S3\_polyQ\_add})
\begin{equation}
\label{eq:Q-add}
  \tmin\bigl(Q(n, 2^k - 1),\, S_3\bigr) + 3\cdot 2^{n+k} = 2k\cdot 2^{n+k} + 4\cdot 2^n
\end{equation}
for all $1 \le k \le n$, by induction on $k$.
At $k = 1$, Theorem~\ref{thm:blockzero}(i) gives $\tmin(Q(n, 1), S_3) = 2^{n+1}$, and indeed $2^{n+1} + 3\cdot 2^{n+1} = 2\cdot 2^{n+1} + 4\cdot 2^n$.
For $k \to k + 1$ ($1 \le k < n$), applying Lemma~\ref{lem:rec-k} (specifically~\eqref{eq:rec-k}) and the induction hypothesis gives
\begin{align*}
  \tmin\bigl(Q(n, 2^{k+1} - 1),\, S_3\bigr) + 3\cdot 2^{n+k+1}
  &= k\cdot 2^{n+k+1} + 2^{n+k} + 6\cdot 2^{n+k}\\
  &\quad + \bigl(2k\cdot 2^{n+k} + 4\cdot 2^n - 3\cdot 2^{n+k}\bigr)\\
  &= (2k + 2)\cdot 2^{n+k+1} + 4\cdot 2^n,
\end{align*}
establishing~\eqref{eq:Q-add}, which is equivalent to~\eqref{eq:exact-Q} in $\Z$ (and directly in $\N$ for $2 \le k \le n$, \lean{stopTime\_S3\_polyQ\_two\_pow\_sub\_one}).

We next deduce the general three-parameter orbit identity (\lean{stopTime\_S3\_polyQ\_orbit\_add})
\begin{equation}
\label{eq:Q-orbit-add}
  \tmin\bigl(Q(n, 2^k - 2^{k-\ell}),\, S_3\bigr) + 3\cdot 2^{n+k} = (k + \ell)\cdot 2^{n+k} + 4\cdot 2^n
\end{equation}
for all $1 \le \ell \le k \le n$.
When $\ell = k$, $2^k - 2^{k-\ell} = 2^k - 1$ and~\eqref{eq:Q-orbit-add} coincides with~\eqref{eq:Q-add}.
When $1 \le \ell \le k - 1$ (so $k \ge 2$), chaining Theorem~\ref{thm:tail-collapse} for $j = k - \ell,\, k - \ell + 1,\, \dots,\, k - 2$ (\lean{tail\_window\_orbit\_to\_half}; $0$ steps when $\ell = 1$, where $2^k - 2^{k-1} = 2^{k-1}$) yields
\[
  S_3^{[(\ell - 1)\cdot 2^{n+k}]}\bigl(Q(n, 2^k - 2^{k-\ell})\bigr) = Q(n, 2^{k-1}).
\]
Since $\deg Q(n, 2^{k-1}) = 2^{k-1}(2^n + 1) > 0$, degree antitonicity ensures that $1$ is never visited prior to step $(\ell - 1)2^{n+k}$.
Combining with Corollary~\ref{cor:top-half}(ii) and~\eqref{eq:Q-add} at $k - 1$ therefore gives
\begin{align*}
  \tmin\bigl(Q(n, 2^k - 2^{k-\ell}),\, S_3\bigr) + 3\cdot 2^{n+k}
  &= (\ell - 1)\,2^{n+k} + 2^{n+k-1} + 3\cdot 2^{n+k}\\
  &\quad + \tmin\bigl(Q(n, 2^{k-1} - 1),\, S_3\bigr)\\
  &= (\ell + 2)\,2^{n+k} + 2^{n+k-1}\\
  &\quad + \bigl(2(k - 1)\,2^{n+k-1} + 4\cdot 2^n - 3\cdot 2^{n+k-1}\bigr)\\
  &= (k + \ell)\,2^{n+k} + 4\cdot 2^n,
\end{align*}
establishing~\eqref{eq:Q-orbit-add}, which is equivalent to~\eqref{eq:exact-Q-orbit} in $\Z$ (and directly in $\N$ whenever $k + \ell \ge 3$, \lean{stopTime\_S3\_polyQ\_orbit}).

Every such $g=Q(n,2^k-2^{k-\ell})$ is odd and self-reciprocal (\lean{reverse\_polyQ}). Applying Proposition~\ref{prop:duality}(ii)--(iii) to $g$ therefore gives the three claimed times under $T_3,T_1,T$ from~\eqref{eq:Q-orbit-add}.
Setting $k = n$ in~\eqref{eq:Q-add} yields $\tmin(P_n, S_3) + 3\cdot 4^n = 2n\cdot 4^n + 4\cdot 2^n$ (\lean{stopTime\_S3\_polyP\_add}), which gives the left-hand side of~\eqref{eq:exact-S3}.
Setting $(n, k) \mapsto (n + 1, n)$ yields $\tmin(R_n, S_3) + 6\cdot 4^n = 4n\cdot 4^n + 8\cdot 2^n$ (\lean{stopTime\_S3\_polyR\_add}), giving the right-hand side of~\eqref{eq:exact-S3}.

Substituting $\deg P_n = 4^n - 1$ and $\deg R_n = 2\cdot 4^n - 2^n - 1$ (\lean{polyR\_natDegree\_expanded}) produces~\eqref{eq:exact-T1} (\lean{stopTime\_T1\_polyP}, \lean{stopTime\_T1\_polyR}) and~\eqref{eq:exact-T} (in subtraction-free additive form for all $n \ge 1$ via \lean{stopTime\_T\_polyP\_add} and \lean{stopTime\_T\_polyR\_add}, and directly in $\N$ for $n \ge 2$ via \lean{stopTime\_T\_polyP} and \lean{stopTime\_T\_polyR}).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:That}]
(i) Writing $g = \sum_{j} g_j x^j$ and $f = \sum_{j} f_j x^j$ in $\F_2[x]$ (with $g_j = 0$ for $j > \deg g$ and $f_j = 0$ for $j > \deg f$), observe that $\deg(\Phi^{-1}(f)) = \deg f$ (for $f = 0$ both sides vanish; for $f \neq 0$, $[x^{\deg f}]\Phi^{-1}(f) = f_{\deg f} + f_{\deg f + 1} = 1$ and $[x^r]\Phi^{-1}(f) = 0$ for $r > \deg f$).
Hence, for every $k \in \N$,
\[
  [x^k]\Phi^{-1}(\Phi(g))
  = \sum_{j=k}^{\deg g} g_j + \sum_{j=k+1}^{\deg g} g_j = g_k
\]
in $\F_2$ (with empty sums vanishing when $k > \deg g$), while for $\Phi(\Phi^{-1}(f))$ we have $[x^k]\Phi(\Phi^{-1}(f)) = \sum_{j=k}^{\deg f} (f_j + f_{j+1}) = f_k + f_{\deg f + 1} = f_k$ when $k \le \deg f$ (telescoping in $\F_2$) and $[x^k]\Phi(\Phi^{-1}(f)) = 0 = f_k$ when $k > \deg f$ (empty sum).
This self-contained verification (cf.~\cite[Lemma~2.1(1),(4),(5),(6)]{Inselmann2024}) shows $\Phi^{-1} \circ \Phi = \mathrm{id}$ and $\Phi \circ \Phi^{-1} = \mathrm{id}$.
Moreover $\Phi^{-1}(1) = 1 + 0 = 1$, hence $\Phi(1) = \Phi(\Phi^{-1}(1)) = 1$.

(ii) Since $\Phi^{-1}$ is injective by~(i) and $\Phi^{-1}(\hat{T}(f)) = T_1(\Phi^{-1}(f))$, it suffices to verify that $[x^k]\Phi^{-1}(q) = [x^k]T_1(\Phi^{-1}(f))$ for every $k \in \N$, where $q = \sum_j q_j x^j$ denotes the right-hand side of~\eqref{eq:That-piecewise}.
Note that for any $p = \sum_j p_j x^j \in \F_2[x]$, $[x^k]((p + p(0))/x) = p_{k+1}$.
If $\Phi^{-1}(f)(0) = f_0 + f_1 = 0$, then $T_1(\Phi^{-1}(f)) = \Phi^{-1}(f)/x$ has $x^k$-coefficient $[x^{k+1}]\Phi^{-1}(f) = f_{k+1} + f_{k+2}$, while $q = (f + f(0))/x$ satisfies $q_k = f_{k+1}$ and thus $[x^k]\Phi^{-1}(q) = q_k + q_{k+1} = f_{k+1} + f_{k+2}$.
If $\Phi^{-1}(f)(0) = f_0 + f_1 = 1$, then $((x+1)\Phi^{-1}(f) + 1)(0) = 0$ and $T_1(\Phi^{-1}(f)) = ((x+1)\Phi^{-1}(f) + 1)/x$ has $x^k$-coefficient $[x^{k+1}]((x+1)\Phi^{-1}(f)) = [x^k]\Phi^{-1}(f) + [x^{k+1}]\Phi^{-1}(f) = (f_k + f_{k+1}) + (f_{k+1} + f_{k+2}) = f_k + f_{k+2}$ in $\F_2$; meanwhile $((x+1)f + f(0))(0) = 0$, so $q = ((x+1)f + f(0))/x$ satisfies $q_k = [x^{k+1}]((x+1)f) = f_k + f_{k+1}$ and thus $[x^k]\Phi^{-1}(q) = q_k + q_{k+1} = (f_k + f_{k+1}) + (f_{k+1} + f_{k+2}) = f_k + f_{k+2}$.

(iii) By~(i), $\hat{T}^{[t]}(f) = \Phi(T_1^{[t]}(\Phi^{-1}(f)))$ for all $t \in \N$ (including $t = 0$).
For every odd polynomial $f \in \F_2[x]$ (including $f = 1$), we have $\Phi^{-1}(f) = f + (f + 1)/x = ((x+1)f + 1)/x = T_1(f)$, so $\hat{T}^{[t]}(f) = \Phi(T_1^{[t+1]}(f))$ for all $t \in \N$.
Because $\Phi$ is a bijection fixing~$1$, $\hat{T}^{[t]}(f) = 1 \iff T_1^{[t+1]}(f) = 1$ for all $t \in \N$.
When $f$ is odd and $f \neq 1$, $f$ terminates under $T_1$ (Proposition~\ref{prop:duality}(iii)) and $T_1^{[0]}(f) = f \neq 1$, so $\tmin(f, T_1) \ge 1$; taking the least $t \in \N$ yields termination under $\hat{T}$ with $\hat{\tau}(f) = \tmin(f, T_1) - 1$.
For $n \ge 1$, $P_n$ is odd of degree $4^n - 1 \ge 3$ (hence $P_n \neq 1$), so substituting~\eqref{eq:exact-T1} of Theorem~\ref{thm:exact} gives $\hat{\tau}(P_n) = (2n - 2)\,4^n + 4\cdot 2^n - 2 \sim 2n\cdot 4^n$.
\end{proof}

\subsection{Odd degree padding and proof of \texorpdfstring{Theorem~\ref{thm:lower}}{Theorem B}}

To extend the super-linear lower bound from the sparse degrees $\deg P_n$ and $\deg R_n$ to \emph{every} integer degree $d \ge 15$, we introduce an odd degree-padding operator. Starting from an odd $g$ with $\deg g\le d$, adding $x^d$ whenever $d > \deg g$ (and leaving $g$ unchanged when $d = \deg g$, where adding $x^d$ in characteristic~$2$ would cancel the leading term) yields an odd polynomial $h$ of exact degree $d$ satisfying $\trunc{h}{\deg g} = g$, so truncation monotonicity preserves the $S_3$-stopping-time lower bound and reversing then transfers it to $T$ and $T_1$ via Proposition~\ref{prop:duality}(iii).

\begin{definition}[Odd degree padding; \lean{padOdd}]
\label{def:padOdd}
For $d \in \N$ and $g \in \F_2[x]$, define
\[
  \padOdd(d, g) := \begin{cases}
    \rev{g} & \text{if } d = \deg g,\\[4pt]
    \rev{x^d + g} & \text{if } d \neq \deg g.
  \end{cases}
\]
\end{definition}

\begin{lemma}[Properties of $\padOdd$; \lean{padOdd\_props}]
\label{lem:padOdd}
Let $g \in \F_2[x]$ be odd with $\deg g \le d$.
Then $f := \padOdd(d, g)$ (Definition~\ref{def:padOdd}) is an odd polynomial of exact degree $d$ that terminates under $T$ and $T_1$ and satisfies
\[
  \tmin(f, T) \ge 2\,\tmin(g, S_3) + d
  \qquad\text{and}\qquad
  \tmin(f, T_1) \ge \tmin(g, S_3) + d.
\]
\end{lemma}

\begin{proof}
If $d = \deg g$, then $f = \rev{g}$ is odd of degree $d$ with $\rev{f} = g$, so Proposition~\ref{prop:duality}(iii) gives both inequalities with equality.
If $\deg g < d$, set $h := x^d + g$.
Then $h$ is odd of exact degree $d$, so $f = \rev{h}$ is odd of degree $d$ with $\rev{f} = h$.
Moreover $\trunc{h}{\deg g} = \trunc{x^d}{\deg g} + \trunc{g}{\deg g} = g$, so Truncation Monotonicity (Proposition~\ref{prop:trunc-mono}) yields $\tmin(g, S_3) \le \tmin(h, S_3)$.
Applying Proposition~\ref{prop:duality}(iii) to $f$ gives $\tmin(f, T) = 2\tmin(h, S_3) + d \ge 2\tmin(g, S_3) + d$ and $\tmin(f, T_1) = \tmin(h, S_3) + d \ge \tmin(g, S_3) + d$.
\end{proof}

\begin{remark}[Padding and the odd maximum]
\label{rem:padOdd-role}
For an odd self-reciprocal $g$ with $\deg g\le d$, the polynomial $h=x^{d-\deg g}g$ satisfies $\tmin(h,T)=2\,\tmin(g,S_3)+d$ and $\tmin(h,T_1)=\tmin(g,S_3)+d$ by Proposition~\ref{prop:duality}(iii)--(iv). It is even if $\deg g<d$ and equals the odd polynomial $g$ otherwise.
In fact $\sigma_{\mathrm{odd}}(d)=\sigma(d)$ for every $d\ge0$. Given any nonzero $h$ of degree $d$, take $g=\rev{\stripX(h)}$. This $g$ is odd with $\deg g\le d$. By the same proposition, $\tmin(h,T)=2\,\tmin(g,S_3)+d$. Lemma~\ref{lem:padOdd} gives an odd polynomial $\padOdd(d,g)$ of degree $d$ with at least this stopping time. Maximizing gives $\sigma(d)\le\sigma_{\mathrm{odd}}(d)$, and the opposite inequality follows by inclusion. The maxima exist since each degree class is finite, includes an odd polynomial, and all nonzero inputs terminate.
\end{remark}

\begin{proposition}[Two-anchor dyadic lower bound; \lean{dyadic\_lower\_bound}]
\label{prop:dyadic}
For every integer $d \ge 15$, let $n := \lfloor \log_4(d + 1) \rfloor \ge 2$.
Then there exists an odd polynomial $f \in \F_2[x]$ of exact degree $d$ terminating under $T$ and $T_1$ such that
\[
  \tmin(f, T) \ge (2n - 2)\,d
  \qquad\text{and}\qquad
  2\,\tmin(f, T_1) \ge (2n - 1)\,d.
\]
\end{proposition}

\begin{proof}
Since $d \ge 15 = 4^2 - 1$, we have $n = \lfloor \log_4(d+1) \rfloor \ge 2$ and $4^n - 1 \le d < 4^{n+1} - 1 = 4\cdot 4^n - 1$.
We split $[4^n - 1,\, 4^{n+1} - 1)$ at $\deg R_n = 2\cdot 4^n - 2^n - 1$ (see Figure~\ref{fig:mechanism}(b)):
\begin{itemize}[leftmargin=2em]
  \item \emph{Range~1: $4^n - 1 \le d < \deg R_n$.} Take $f := \padOdd(d, P_n)$.
  Since $\deg P_n = 4^n - 1 \le d < 2\cdot 4^n$ and $2n - 3 \ge 1$, Lemma~\ref{lem:padOdd} and Theorem~\ref{thm:exact} yield
  \begin{align*}
    \tmin(f, T) &\ge 2\,\tmin(P_n, S_3) + d = 2(2n - 3)4^n + 8\cdot 2^n + d \ge (2n - 3)d + d = (2n - 2)d,\\
    2\,\tmin(f, T_1) &\ge 2\,\tmin(P_n, S_3) + 2d \ge (2n - 3)d + 2d = (2n - 1)d.
  \end{align*}
  \item \emph{Range~2: $\deg R_n \le d < 4^{n+1} - 1$.} Take $f := \padOdd(d, R_n)$.
  Since $\deg R_n \le d < 4\cdot 4^n$ and $2(4n - 6) = 4(2n - 3)$, Lemma~\ref{lem:padOdd} and Theorem~\ref{thm:exact} yield
  \begin{align*}
    \tmin(f, T) &\ge 2\,\tmin(R_n, S_3) + d = 2(4n - 6)4^n + 16\cdot 2^n + d \ge (2n - 3)d + d = (2n - 2)d,\\
    2\,\tmin(f, T_1) &\ge 2\,\tmin(R_n, S_3) + 2d \ge (2n - 3)d + 2d = (2n - 1)d. \qedhere
  \end{align*}
\end{itemize}
\end{proof}

\begin{proposition}[Six-anchor discrete $\log_2$ lower bound; \lean{six\_anchor\_log2\_lower\_bound}]
\label{prop:six-anchor}
For every integer $d \ge 65535 = 4^8 - 1$, there exists an odd polynomial $f \in \F_2[x]$ of exact degree $d$ terminating under $T$ and $T_1$ such that
\[
  \tmin(f, T) \ge d\bigl(\lfloor \log_2 d \rfloor + 1\bigr).
\]
\end{proposition}

\begin{proof}
Let $n := \lfloor \log_4(d + 1) \rfloor$; since $d + 1 \ge 65536 = 4^8$, we have $n \ge 8$ and $4^n - 1 \le d < 4^{n+1} - 1$.
Write $q := 2^{n - 3} \ge 32$, so that $2^{n-2} = 2q$, $2^{n-1} = 4q$, $2^n = 8q$, $2^{n+1} = 16q$, $4^n = 64q^2$, and $4^{n+1} = 256q^2$, and put $m := n - 8 \ge 0$ and $r := q - 32 \ge 0$.
Consider the six odd self-reciprocal anchors from Theorem~\ref{thm:exact} (specifically~\eqref{eq:exact-Q-orbit} and~\eqref{eq:exact-S3}):
\begin{align*}
  A_0 &:= P_n = Q(n, 2^n - 1), &
  A_1 &:= Q(n + 1,\, 2^n - 2^{n-2}), &
  A_2 &:= Q(n + 1,\, 2^n - 2^{n-3}),\\
  A_3 &:= R_n = Q(n + 1,\, 2^n - 1), &
  A_4 &:= Q(n + 1,\, 2^{n+1} - 2^{n-1}), &
  A_5 &:= Q(n + 1,\, 2^{n+1} - 2^{n-2}).
\end{align*}
For $A_1,\dots,A_5$ the second arguments of $Q(n+1,\cdot)$ are $6q,7q,8q-1,12q,14q$, respectively. They increase strictly and are below $16q-1$ since $q\ge32$. Also $6q(16q+1)>64q^2-1$. Hence
\[
  4^n - 1 = \deg A_0 < \deg A_1 < \deg A_2 < \deg A_3 < \deg A_4 < \deg A_5 < 4^{n+1} - 1,
\]
partitioning $[4^n - 1,\, 4^{n+1} - 1)$ into six subintervals $[d_i, d_{i+1})$ ($0 \le i \le 5$, with $d_i := \deg A_i$ and $d_6 := 4^{n+1} - 1$).
For the unique $i$ with $d \in [d_i, d_{i+1})$, take $f := \padOdd(d, A_i)$.
By Lemma~\ref{lem:padOdd}, $f$ is odd of exact degree $d$, terminates under $T$ and $T_1$, and satisfies $\tmin(f, T) \ge 2\,\tmin(A_i, S_3) + d$.
The table uses~\eqref{eq:exact-Q-orbit} with $(k,\ell)=(n,2),(n,3),(n+1,2),(n+1,3)$ for $A_1,A_2,A_4,A_5$ respectively and~\eqref{eq:exact-S3} for $A_0,A_3$. Its degree column also gives limiting ratios $d_{i+1}/d_i$ of $3/2,7/6,8/7,3/2,7/6,8/7$, each with error $O(1/q)$ by division by $q^2$. Using only $d_0,d_3,d_6$ gives two ratios $2+O(1/q)$.

In each subinterval we bound $d < D_i$ (taking $D_i = d_{i+1}$ for $i \in \{0, 1, 3, 4\}$, $D_2 = 2\cdot 4^n = 128q^2 > \deg A_3$, and $D_5 = 4^{n+1} = 256q^2 > d_6$) and compare $2\,\tmin(A_i, S_3)$ with $M_i D_i$, where $M_i := 2n$ for $i \in \{0, 1, 2\}$ and $M_i := 2n + 1$ for $i \in \{3, 4, 5\}$:
\begin{center}
\footnotesize
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}clllll@{}}
\toprule
$i$ & Anchor $A_i$ & $\deg A_i$ & $D_i$ & $2\,\tmin(A_i, S_3)$ & $2\,\tmin(A_i, S_3) - M_i D_i$ \\
\midrule
$0$ & $P_n$ & $64q^2 - 1$ & $96q^2 + 6q$ & $(256n - 384)q^2 + 64q$ & $q(64mr + 128r + 2036m + 4064)$ \\
$1$ & $Q(n{+}1, 6q)$ & $96q^2 + 6q$ & $112q^2 + 7q$ & $(256n - 256)q^2 + 128q$ & $q(32mr + 1010m + 16)$ \\
$2$ & $Q(n{+}1, 7q)$ & $112q^2 + 7q$ & $128q^2$ & $256n q^2 + 128q$ & $128q$ \\
$3$ & $R_n$ & $128q^2 - 8q - 1$ & $192q^2 + 12q$ & $(512n - 768)q^2 + 128q$ & $q(128mr + 64r + 4072m + 1972)$ \\
$4$ & $Q(n{+}1, 12q)$ & $192q^2 + 12q$ & $224q^2 + 14q$ & $512n q^2 + 128q$ & $q(64mr + 288r + 2020m + 9106)$ \\
$5$ & $Q(n{+}1, 14q)$ & $224q^2 + 14q$ & $256q^2$ & $(512n + 512)q^2 + 128q$ & $256q^2 + 128q$ \\
\bottomrule
\end{tabular}
\end{center}
Because $m \ge 0$, $r \ge 0$, and $q \ge 32$, every polynomial in the rightmost column is strictly positive, so $M_i d < M_i D_i < 2\,\tmin(A_i, S_3)$ in all six cases, yielding $\tmin(f, T) \ge (M_i + 1)d$.
Finally, in subintervals $i \in \{0, 1, 2\}$ we have $d < \deg R_n < 2\cdot 4^n = 2^{2n + 1}$, whence $\lfloor \log_2 d \rfloor + 1 \le 2n + 1 = M_i + 1$; in subintervals $i \in \{3, 4, 5\}$ we have $d < 4^{n + 1} = 2^{2n + 2}$, whence $\lfloor \log_2 d \rfloor + 1 \le 2n + 2 = M_i + 1$.
In every case $\tmin(f, T) \ge d(\lfloor \log_2 d \rfloor + 1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
For part~(i), let $d \ge 15$ and $n := \lfloor \log_4(d + 1) \rfloor \ge 2$, and let $f$ be the odd degree-$d$ polynomial from Proposition~\ref{prop:dyadic} (\lean{dyadic\_lower\_bound}), which satisfies $\tmin(f, T) \ge (2n - 2)d$ and $2\,\tmin(f, T_1) \ge (2n - 1)d$.
Since $d < d + 1 < 4^{n+1} = 2^{2n + 2}$, we have $\lfloor \log_2 d \rfloor \le 2n + 1$, so $\lfloor \log_2 d \rfloor - 3 \le 2n - 2$ and $\lfloor \log_2 d \rfloor - 2 \le 2n - 1$.
Multiplying by $d$ yields the remaining inequalities of part~(i) (\lean{superlinear\_log2\_lower\_bound}).

For part~(ii), the $4$-term Taylor lower bound for the exponential function (\lean{real\_log\_two\_lt\_seven\_tenths}) gives
\[
  e^{7/10} \ge 1 + \frac{7}{10} + \frac{1}{2}\Bigl(\frac{7}{10}\Bigr)^2 + \frac{1}{6}\Bigl(\frac{7}{10}\Bigr)^3 = \frac{12013}{6000} > 2,
\]
whence $\ln 2 < 7/10$, and therefore $\ln d < (2n + 2)\ln 2 < \frac{7}{10}(2n + 2) = \frac{14n + 14}{10}$ for every $d \ge 1$ with $n = \lfloor \log_4(d + 1) \rfloor$.
\begin{itemize}[leftmargin=2em]
  \item If $d \ge 4095 = 4^6 - 1$, then $n \ge 6$ and $20n - 20 - (14n + 14) = 6n - 34 \ge 2 > 0$, so $\ln d < 2n - 2$, and Proposition~\ref{prop:dyadic} gives $d\ln d \le (2n - 2)d \le \tmin(f, T)$ (\lean{rosenperl\_lower\_bound}).
  \item If $d \ge 255 = 4^4 - 1$, then $n \ge 4$ and $20n - 10 - (14n + 14) = 6n - 24 \ge 0$, so $\ln d < 2n - 1$, and Proposition~\ref{prop:dyadic} gives $d\ln d \le (2n - 1)d \le 2\,\tmin(f, T_1)$ (\lean{shortcut\_superlinear\_lower\_bound}).
\end{itemize}

For part~(iii), let $d \ge 65535 = 4^8 - 1$, and let $f$ be the odd degree-$d$ polynomial from Proposition~\ref{prop:six-anchor} satisfying $\tmin(f, T) \ge d(\lfloor \log_2 d \rfloor + 1)$.
Since $d < 2^{\lfloor \log_2 d \rfloor + 1}$, taking logarithms gives $\ln d < (\lfloor \log_2 d \rfloor + 1)\ln 2$.
For every real base $b \ge 2$, we have $0 < \ln 2 \le \ln b$, so
\[
  \log_b d = \frac{\ln d}{\ln b} \le \frac{\ln d}{\ln 2} = \log_2 d < \lfloor \log_2 d \rfloor + 1,
\]
and multiplying by $d > 0$ yields $d\log_b d < d(\lfloor \log_2 d \rfloor + 1) \le \tmin(f, T)$ (\lean{rosenperl\_logb\_lower\_bound}).

Finally, the asymptotic $\liminf$ bounds follow immediately from part~\textup{(i)}: dividing by $d\log_2 d$ gives $\sigma_{\mathrm{odd}}(d)/(d\log_2 d) \ge (\lfloor \log_2 d \rfloor - 3)/\log_2 d \to 1$ as $d \to \infty$, whence
\[
  \liminf_{d\to\infty} \frac{\sigma_{\mathrm{odd}}(d)}{d\log_2 d} \ge 1
  \qquad\text{and}\qquad
  \liminf_{d\to\infty} \frac{\sigma_{\mathrm{odd}}(d)}{d\ln d} \ge \frac{1}{\ln 2} \approx 1.443. \qedhere
\]
\end{proof}

\begin{remark}[Remaining gap and odd characteristic]
Theorem~\ref{thm:lower} combined with~\cite[Theorem~1.1]{ABP2024} shows that the maximal stopping time in $\F_2[x]$ satisfies
\[
  \sigma(d) = \Omega(d \log d)
  \qquad\text{and}\qquad
  \sigma(d) = O(d^{1.5}).
\]
The estimates leave the exact order in Question~4.1 of~\cite{ABP2024} undetermined. Question~4.3 there asks for the growth of the maximum over $\F_p[x]$ for prime $p$, with the time measured to periodicity for the map sending $f$ to $(x+1)f-f(0)$ if $f(0)\ne0$ and to $f/x$ otherwise.
For $p=2$, every nonzero $f\in\F_2[x]$ reaches $1$ by Proposition~\ref{prop:duality}(iv). Since $T(1)=x$ and $T(x)=1$, the only nonzero cycle is $\{1,x\}$. Each such $f$ first hits $1$ on entering this cycle or one step later.
Whether a super-linear lower bound holds for odd primes is one aspect of that question beyond the scope of our argument.
\end{remark}

\section{Formalization in Lean~4 and Reproducibility}
\label{sec:formal}

\subsection{Module architecture and code statistics}

The archive uses Lean~4 (\texttt{leanprover/lean4:v4.36.0}) and Mathlib4 (tag \texttt{v4.36.0}), pinned by \texttt{lean-toolchain} and \texttt{lake-manifest.json}. The ten project modules total $6{,}549$ lines (\texttt{wc -l}, LF endings). The formalization includes the truncation, block and tail arguments, the orbit formula, and the degree-by-degree constructions.
Theorem~\ref{thm:exact}'s general $T_3,T_1,T$ identities follow by combining \lean{reverse\_polyQ} and the odd-input theorems in \lean{Duality.lean} with \lean{stopTime\_S3\_polyQ\_orbit\_add}. In this archive the comparisons of maxima in Remark~\ref{rem:padOdd-role}, the limit statements, the non-visit observation after Corollary~\ref{cor:top-half}, and the interpretation in terms of Laurent series are not separate declarations.
Figure~\ref{fig:dag} displays the transitive reduction (Hasse diagram) of the module import DAG, and Table~\ref{tab:modules} lists the exact size and mathematical role of every module.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  mod/.style={draw=black!80, rounded corners=2.5pt, align=center, font=\scriptsize, inner sep=4pt, minimum width=2.85cm, fill=blue!4},
  core/.style={mod, fill=orange!8},
  root/.style={mod, fill=green!7},
  edge/.style={-{Stealth[length=4.5pt]}, semithick, draw=black!70}
]
  \node[mod] (basic) at (6.0, 5.6) {\lean{Basic.lean}\\(353 lines)};
  \node[mod] (trunc) at (6.0, 4.35) {\lean{Truncation.lean}\\(511 lines)};
  \node[mod] (dual)  at (3.0, 3.1) {\lean{Duality.lean}\\(714 lines)};
  \node[mod] (lucas) at (9.0, 3.1) {\lean{LucasBlock.lean}\\(655 lines)};
  \node[core] (bz)   at (3.8, 1.85) {\lean{BlockZero.lean}\\(698 lines)};
  \node[core] (tm)   at (8.2, 1.85) {\lean{TailMonomial.lean}\\(1{,}285 lines)};
  \node[core] (tw)   at (6.0, 0.55) {\lean{TailWindow.lean}\\(1{,}311 lines)};
  \node[mod] (exact) at (6.0, -0.70) {\lean{ExactFormula.lean}\\(420 lines)};
  \node[mod] (lower) at (6.0, -1.95) {\lean{LowerBound.lean}\\(557 lines)};
  \node[root, minimum width=5.2cm] (root) at (6.0, -3.20) {\lean{PolyCollatz.lean} (45 lines): re-exports + 29 \texttt{\#print axioms}};

  \draw[edge] (basic) -- (trunc);
  \draw[edge] (trunc) -- (dual);
  \draw[edge] (trunc) -- (lucas);
  \draw[edge] (dual) -- (bz);
  \draw[edge] (lucas) -- (bz);
  \draw[edge] (lucas) -- (tm);
  \draw[edge] (bz) -- (tw);
  \draw[edge] (tm) -- (tw);
  \draw[edge] (tw) -- (exact);
  \draw[edge] (exact) -- (lower);
  \draw[edge] (lower) -- (root);
\end{tikzpicture}
\caption{Transitive reduction (Hasse diagram) of the dependency order (arrows from prerequisite to importer) of the $10$ Lean~4 modules in \texttt{PolyCollatz} ($6{,}549$ lines total; $11$ cover edges).}
\label{fig:dag}
\end{figure}

\begin{table}[p]
\centering
\caption{Module inventory and exact line counts (\texttt{wc -l}) of the Lean~4 formalization.}
\label{tab:modules}
\small
\begin{tabular}{@{}lrr>{\raggedright\arraybackslash}p{7.3cm}@{}}
\toprule
Module file & Lines & Bytes & Key formalized definitions and theorems \\
\midrule
\lean{PolyCollatz/Basic.lean} & 353 & 13{,}185 & \lean{T}, \lean{T1}, \lean{stripX}, \lean{T3}, \lean{S3}, \lean{Terminates}, \lean{stopTime}, \lean{polyQ}, \lean{polyP}, \lean{polyR} \\
\lean{PolyCollatz/Truncation.lean} & 511 & 21{,}786 & \lean{trunc}, \lean{S3\_iter\_eq\_trunc}, \lean{S3\_gap\_jump}, \lean{S3\_gap\_stay\_of\_coeff}, \lean{S3\_low\_term\_invariance}, \lean{S3\_trunc\_monotone}, \lean{one\_add\_X\_pow\_two\_pow}, \lean{S3\_period\_power\_collapse} \\
\lean{PolyCollatz/Duality.lean} & 714 & 31{,}159 & \lean{terminates\_S3\_of\_odd}, \lean{rev\_T3\_eq\_S3\_rev}, \lean{terminates\_T\_of\_ne\_zero}, \lean{terminates\_T1\_of\_ne\_zero}, \lean{stopTime\_T\_eq\_two\_mul\_S3\_add\_natDegree}, \lean{stopTime\_T1\_eq\_S3\_add\_natDegree}, \lean{two\_mul\_stopTime\_T1\_eq\_stopTime\_T\_add\_natDegree}, \lean{PhiInv}, \lean{Phi}, \lean{That}, \lean{That\_eq\_piecewise}, \lean{stopTime\_That\_eq\_stopTime\_T1\_sub\_one}, \lean{reverse\_polyQ} \\
\lean{PolyCollatz/LucasBlock.lean} & 655 & 26{,}251 & \lean{coeff\_one\_add\_X\_pow}, \lean{one\_add\_X\_pow\_sub\_mul\_geom}, \lean{HBlock}, \lean{EBlock}, \lean{X\_pow\_mul\_HBlock}, \lean{one\_add\_X\_pow\_mul\_polyQ\_blocks} \\
\lean{PolyCollatz/BlockZero.lean} & 698 & 35{,}727 & \lean{blockZero\_shift\_identity}, \lean{S3\_polyQ\_one\_stopTime}, \lean{blockZero\_natDegree}, \lean{top\_drop\_collapse}, \lean{half\_power\_reduction} \\
\lean{PolyCollatz/TailMonomial.lean} & 1{,}285 & 66{,}699 & Bitwise block-submask toolkit, \lean{three\_monomial\_trajectory}, \lean{four\_monomial\_trajectory} \\
\lean{PolyCollatz/TailWindow.lean} & 1{,}311 & 70{,}833 & \lean{deficit}, \lean{EBlock\_mul\_pow\_d}, \lean{HBlock\_mul\_pow\_d\_C}, \lean{phase1\_drop\_to\_d}, \lean{tail\_window\_step}, \lean{tail\_window\_collapse} \\
\lean{PolyCollatz/ExactFormula.lean} & 420 & 20{,}658 & \lean{stopTime\_S3\_polyQ\_orbit\_add}, \lean{stopTime\_S3\_polyQ\_orbit}, \lean{stopTime\_S3\_polyQ\_add}, \lean{stopTime\_S3\_polyQ\_two\_pow\_sub\_one}, \lean{stopTime\_S3\_polyP\_add}, \lean{stopTime\_S3\_polyP}, \lean{stopTime\_T1\_polyP}, \lean{stopTime\_T\_polyP\_add}, \lean{stopTime\_T\_polyP}, \lean{stopTime\_That\_polyP}, \lean{stopTime\_S3\_polyR\_add}, \lean{stopTime\_S3\_polyR}, \lean{stopTime\_T1\_polyR}, \lean{stopTime\_T\_polyR\_add}, \lean{stopTime\_T\_polyR} \\
\lean{PolyCollatz/LowerBound.lean} & 557 & 28{,}445 & \lean{padOdd}, \lean{dyadic\_lower\_bound}, \lean{superlinear\_log2\_lower\_bound}, \lean{rosenperl\_lower\_bound}, \lean{shortcut\_superlinear\_lower\_bound}, \lean{six\_anchor\_log2\_lower\_bound}, \lean{rosenperl\_logb\_lower\_bound} \\
\lean{PolyCollatz.lean} & 45 & 1{,}881 & Root re-export and $29$ \texttt{\#print axioms} checks \\
\midrule
\textbf{Total (10 files)} & \textbf{6{,}549} & \textbf{316{,}624} & \textbf{Zero \textnormal{\texttt{sorry}}, zero \textnormal{\texttt{admit}}, zero custom axioms} \\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier
\subsection{Specification fidelity, \texorpdfstring{\textnormal{\texttt{Nat}}}{Nat} truncated subtraction, and totalization}

Table~\ref{tab:spec} gives the defining expressions and two representative signatures. We suppress namespace qualifiers and display the hypotheses of the first signature as implications. The coefficient ring is \texttt{ZMod 2}. For $f=\sum_j f_jx^j$, \texttt{f.divX} has coefficients $f_{j+1}$, so it represents $(f+f(0))/x$ even for odd $f$. For nonzero $f$, \texttt{f.natTrailingDegree} is $v_x(f)$, and it is $0$ at zero. Thus \lean{stripX} also sends $0$ to $0$. The archive includes a guide to the declarations in \texttt{SPEC\_MAPPING.md}.
In particular, \lean{S3\_eq\_of\_ne\_zero} and \lean{S3\_zero} verify that \mbox{\texttt{S3 f = (X + 1) * f + X \^{} (f.natDegree + 1)}} for $f \neq 0$ and \texttt{S3 0 = 0} (matching Definition~\ref{def:maps}), while \lean{That\_eq\_piecewise} proves the piecewise formula~\eqref{eq:That-piecewise} from \lean{Phi}, \lean{PhiInv}, and \lean{T1}.

\begin{table}[ht]
\centering
\caption{Core Lean~4 definitions and representative theorem signatures over \texttt{(ZMod 2)[X]}.}
\label{tab:spec}
\scriptsize
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{4pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}ll@{}}
\toprule
Identifier & Defining expression or theorem signature \\
\midrule
\lean{T f} & \texttt{if f.coeff 0 = 0 then f.divX else (X + 1) * f + 1} \\
\lean{T1 f} & \texttt{if f.coeff 0 = 0 then f.divX else ((X + 1) * f + 1).divX} \\
\lean{stripX f} & \texttt{Polynomial.divX\^{}[f.natTrailingDegree] f} \\
\lean{T3 f} & \texttt{stripX ((X + 1) * f + 1)} \\
\lean{S1 f} & \texttt{(X + 1) * f} \\
\lean{S2 f} & \texttt{if f = 0 then 0 else f + X \^{} f.natDegree} \\
\lean{S3 f} & \texttt{S2 (S1 f)} \\
\lean{PhiInv f} & \texttt{f + f.divX} \\
\lean{Phi g} & \texttt{$\sum$ k $\in$ Finset.range (g.natDegree + 1),} \\
 & \texttt{\quad C ($\sum$ j $\in$ Finset.Ico k (g.natDegree + 1), g.coeff j) * X \^{} k} \\
\lean{That f} & \texttt{Phi (T1 (PhiInv f))} \\
\lean{Terminates F f} & \texttt{$\exists$ t : $\N$, F\^{}[t] f = 1} \\
\lean{stopTime F f} & \texttt{open Classical in if h : Terminates F f then Nat.find h else 0} \\
\lean{polyQ n m} & \texttt{$\sum$ s $\in$ Finset.range (m + 1), X \^{} (s * (2 \^{} n + 1))} \\
\lean{polyP n} & \texttt{polyQ n (2 \^{} n - 1)} \\
\lean{polyR n} & \texttt{polyQ (n + 1) (2 \^{} n - 1)} \\
\lean{padOdd d g} & \texttt{if d = g.natDegree then g.reverse else (X \^{} d + g).reverse} \\
\midrule
\lean{stopTime\_S3\_polyQ\_orbit\_add} & \texttt{$\forall$ \{n k l : $\N$\}, 1 $\le$ l $\to$ l $\le$ k $\to$ k $\le$ n $\to$} \\
 & \texttt{\quad Terminates S3 (polyQ n (2 \^{} k - 2 \^{} (k - l))) $\land$} \\
 & \texttt{\quad stopTime S3 (polyQ n (2 \^{} k - 2 \^{} (k - l))) + 3 * 2 \^{} (n + k)} \\
 & \texttt{\qquad = (k + l) * 2 \^{} (n + k) + 4 * 2 \^{} n} \\
\lean{rosenperl\_logb\_lower\_bound} & \texttt{$\forall$ d $\ge$ 65535, $\exists$ f : (ZMod 2)[X], f.natDegree = d $\land$ f.coeff 0 = 1} \\
 & \texttt{\quad $\land$ Terminates T f $\land$ Terminates T1 f $\land$ $\forall$ b : $\R$, 2 $\le$ b $\to$} \\
 & \texttt{\quad (d : $\R$) * Real.logb b (d : $\R$) < (stopTime T f : $\R$)} \\
\bottomrule
\end{tabular}%
}
\end{table}

Three points clarify the correspondence with the mathematical statements.
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item \emph{Natural-number truncated subtraction (\texttt{Nat} monus).}
  In Lean, subtraction on \texttt{Nat} truncates negative values to \texttt{0}.
  Consequently, the explicit closed forms in \lean{ExactFormula.lean} containing $(k + \ell - 3)$, $(2k - 3)$, $(2n - 3)$, $(4n - 5)$, $(4n - 6)$, or $(8n - 10)$---namely \lean{stopTime\_S3\_polyQ\_orbit} ($k + \ell \ge 3$), \lean{stopTime\_S3\_polyQ\_two\_pow\_sub\_one} ($k \ge 2$), \lean{stopTime\_S3\_polyP} ($n \ge 2$), \lean{stopTime\_T\_polyP} ($n \ge 2$), \lean{stopTime\_S3\_polyR} ($n \ge 2$), and \lean{stopTime\_T\_polyR} ($n \ge 2$)---exclude $k=\ell=1$ or $n=1$ as appropriate, since evaluating those factors at the excluded parameters would give $0$ instead of a negative integer.
  The full mathematical range $1 \le \ell \le k \le n$ and $n \ge 1$ of Theorem~\ref{thm:exact} is formally captured by moving potentially negative contributions to the other side of the equality in \lean{stopTime\_S3\_polyQ\_orbit\_add}, \lean{stopTime\_S3\_polyQ\_add}, \lean{stopTime\_S3\_polyP\_add}, \lean{stopTime\_T\_polyP\_add}, \lean{stopTime\_S3\_polyR\_add}, and \lean{stopTime\_T\_polyR\_add}, whereas \lean{stopTime\_T1\_polyP}, \lean{stopTime\_T1\_polyR}, and \lean{stopTime\_That\_polyP} hold directly for $n \ge 1$ because $(2n - 2)$ and $(4n - 4)$ vanish without underflow at $n = 1$ (giving $7$, $13$, and $6$, respectively).
  \par For $d\ge15$ we have $n=\lfloor\log_4(d+1)\rfloor\ge2$ and $\lfloor\log_2d\rfloor\ge3$, so the lower bounds in items~24--25 of Table~\ref{tab:axioms} incur no underflow. Item~28 uses $\lfloor\log_2d\rfloor+1$. Items~26, 27 and~29 compare real numbers after coercion from $\N$.
  \item \emph{Totalization of \lean{stopTime} and termination coverage.}
  The definition \lean{stopTime F f} defaults to \texttt{0} when \lean{Terminates F f} does not hold.
  Table~\ref{tab:axioms} lists the $29$ declarations selected in \lean{PolyCollatz.lean}. For each, \texttt{\#print axioms} reports axioms used through its dependencies. This check concerns the stated Lean types. For example, item~1 has an auxiliary bound $D$ and hypothesis $\deg f\le D$, discharged by taking $D=\deg f$. The $T_3$ identity is a separate declaration, \lean{stopTime\_T3\_eq\_S3\_rev}.
  Of the selected declarations, the $24$ audited duality, exact-formula, and lower-bound stopping-time theorems for $S_3, T_1, T, \hat{T}$ (items~4--5, 8--29) explicitly conjoin \lean{Terminates} alongside the stopping-time equality or inequality. The universal relation \lean{two\_mul\_stopTime\_T1\_eq\_stopTime\_T\_add\_natDegree} (item~6) applies to every nonzero $f \in \F_2[x]$, whose unconditional termination under $T$ and $T_1$ is established by items~2--3. The remaining $4$ audited entries are the three standalone universal termination theorems \lean{terminates\_S3\_of\_odd}, \lean{terminates\_T\_of\_ne\_zero}, and \lean{terminates\_T1\_of\_ne\_zero} (items~1--3) together with the operator equivalence \lean{That\_eq\_piecewise}~\eqref{eq:That-piecewise} (item~7).
  In items~4--5, termination of $S_3$ on the reversed odd input follows from item~1. For item~8, item~3 guarantees termination under $T_1$ for the odd input $f\ne1$, so $\tmin(f,T_1)\ge1$ before subtracting one.
  \item \emph{Witnesses and quantifiers.} Items~24 and~25 each give a single witness for both maps. The proof of item~25 takes the witness of item~24 and weakens its two bounds. Similarly, item~29 takes the witness of item~28 before introducing the base $b$. The two conclusions in Theorem~\ref{thm:lower}(iii) therefore hold for the same polynomial. The archive states the bounds separately and proves the comparisons inside the proofs.
\end{enumerate}

\FloatBarrier
\subsection{Axiom audit and reproducibility}

In the archived project, the comment- and string-aware source scan in \texttt{verify.sh} over the $10$ \texttt{.lean} files reports no occurrences in code of \texttt{sorry}, \texttt{admit}, custom \texttt{axiom}, \texttt{native\_decide}, \texttt{unsafe}, \texttt{implemented\_by}, \texttt{partial}, \texttt{ofReduceBool}, or \texttt{trustCompiler}.
Compiling the full library with \texttt{lake build} succeeds with exit code~$0$, and executing \texttt{lake env lean PolyCollatz.lean} prints the exact axiom dependencies summarized in Table~\ref{tab:axioms}.

For the versioned sources and verification script see the data and code availability statement.
With \texttt{leanprover/lean4:v4.36.0} installed via \texttt{elan}, run the following in the root of the unpacked project.
\begin{verbatim}
  lake exe cache get
  lake build
  lake env lean PolyCollatz.lean
\end{verbatim}
The first command fetches cached Mathlib artifacts. With Bash and standard Unix utilities, \texttt{bash verify.sh} checks LF endings, prints file sizes, runs the scan and build, and checks the $29$ axiom reports against an explicit list.

\begin{table}[!htbp]
\centering
\caption{\texttt{\#print axioms} results for the $29$ declarations selected in \lean{PolyCollatz.lean}.}
\label{tab:axioms}
\scriptsize
\setlength{\tabcolsep}{2.8pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}cllc@{}}
\toprule
\# & Lean theorem identifier & Location & Axioms \\
\midrule
1 & {\ttfamily terminates\_S3\_of\_odd} & {\ttfamily Duality.lean:33} & {\ttfamily [propext, Classical.choice, Quot.sound]} \\
2 & {\ttfamily terminates\_T\_of\_ne\_zero} & {\ttfamily Duality.lean:460} & {\ttfamily [propext, Classical.choice, Quot.sound]} \\
3 & {\ttfamily terminates\_T1\_of\_ne\_zero} & {\ttfamily Duality.lean:468} & {\ttfamily [propext, Classical.choice, Quot.sound]} \\
4 & {\ttfamily stopTime\_T\_eq\_two\_mul\_S3\_add\_natDegree} & {\ttfamily Duality.lean:451} & {\ttfamily [propext, Classical.choice, Quot.sound]} \\
5 & {\ttfamily stopTime\_T1\_eq\_S3\_add\_natDegree} & {\ttfamily Duality.lean:455} & {\ttfamily [propext, Classical.choice, Quot.sound]} \\
6 & {\ttfamily two\_mul\_stopTime\_T1\_eq\_stopTime\_T\_add\_natDegree} & {\ttfamily Duality.lean:507} & {\ttfamily [propext, Classical.choice, Quot.sound]} \\
7 & {\ttfamily That\_eq\_piecewise} & {\ttfamily Duality.lean:641} & {\ttfamily [propext, Classical.choice, Quot.sound]} \\
8 & {\ttfamily stopTime\_That\_eq\_stopTime\_T1\_sub\_one} & {\ttfamily Duality.lean:687} & {\ttfamily [propext, Classical.choice, Quot.sound]} \\
9 & {\ttfamily stopTime\_S3\_polyQ\_orbit\_add} & {\ttfamily ExactFormula.lean:168} & {\ttfamily [propext, Classical.choice, Quot.sound]} \\
10 & {\ttfamily stopTime\_S3\_polyQ\_orbit} & {\ttfamily ExactFormula.lean:217} & {\ttfamily [propext, Classical.choice, Quot.sound]} \\
11 & {\ttfamily stopTime\_S3\_polyQ\_add} & {\ttfamily ExactFormula.lean:93} & {\ttfamily [propext, Classical.choice, Quot.sound]} \\
12 & {\ttfamily stopTime\_S3\_polyQ\_two\_pow\_sub\_one} & {\ttfamily ExactFormula.lean:119} & {\ttfamily [propext, Classical.choice, Quot.sound]} \\
13 & {\ttfamily stopTime\_S3\_polyP\_add} & {\ttfamily ExactFormula.lean:244} & {\ttfamily [propext, Classical.choice, Quot.sound]} \\
14 & {\ttfamily stopTime\_S3\_polyP} & {\ttfamily ExactFormula.lean:253} & {\ttfamily [propext, Classical.choice, Quot.sound]} \\
15 & {\ttfamily stopTime\_T1\_polyP} & {\ttfamily ExactFormula.lean:264} & {\ttfamily [propext, Classical.choice, Quot.sound]} \\
16 & {\ttfamily stopTime\_T\_polyP\_add} & {\ttfamily ExactFormula.lean:279} & {\ttfamily [propext, Classical.choice, Quot.sound]} \\
17 & {\ttfamily stopTime\_T\_polyP} & {\ttfamily ExactFormula.lean:293} & {\ttfamily [propext, Classical.choice, Quot.sound]} \\
18 & {\ttfamily stopTime\_That\_polyP} & {\ttfamily ExactFormula.lean:312} & {\ttfamily [propext, Classical.choice, Quot.sound]} \\
19 & {\ttfamily stopTime\_S3\_polyR\_add} & {\ttfamily ExactFormula.lean:333} & {\ttfamily [propext, Classical.choice, Quot.sound]} \\
20 & {\ttfamily stopTime\_S3\_polyR} & {\ttfamily ExactFormula.lean:347} & {\ttfamily [propext, Classical.choice, Quot.sound]} \\
21 & {\ttfamily stopTime\_T1\_polyR} & {\ttfamily ExactFormula.lean:370} & {\ttfamily [propext, Classical.choice, Quot.sound]} \\
22 & {\ttfamily stopTime\_T\_polyR\_add} & {\ttfamily ExactFormula.lean:387} & {\ttfamily [propext, Classical.choice, Quot.sound]} \\
23 & {\ttfamily stopTime\_T\_polyR} & {\ttfamily ExactFormula.lean:403} & {\ttfamily [propext, Classical.choice, Quot.sound]} \\
24 & {\ttfamily dyadic\_lower\_bound} & {\ttfamily LowerBound.lean:100} & {\ttfamily [propext, Classical.choice, Quot.sound]} \\
25 & {\ttfamily superlinear\_log2\_lower\_bound} & {\ttfamily LowerBound.lean:163} & {\ttfamily [propext, Classical.choice, Quot.sound]} \\
26 & {\ttfamily rosenperl\_lower\_bound} & {\ttfamily LowerBound.lean:224} & {\ttfamily [propext, Classical.choice, Quot.sound]} \\
27 & {\ttfamily shortcut\_superlinear\_lower\_bound} & {\ttfamily LowerBound.lean:252} & {\ttfamily [propext, Classical.choice, Quot.sound]} \\
28 & {\ttfamily six\_anchor\_log2\_lower\_bound} & {\ttfamily LowerBound.lean:285} & {\ttfamily [propext, Classical.choice, Quot.sound]} \\
29 & {\ttfamily rosenperl\_logb\_lower\_bound} & {\ttfamily LowerBound.lean:523} & {\ttfamily [propext, Classical.choice, Quot.sound]} \\
\bottomrule
\end{tabular}%
}
\end{table}

\FloatBarrier
\appendix
\renewcommand{\thesection}{\Alph{section}}
\makeatletter
\renewcommand{\@seccntformat}[1]{Appendix~\csname the#1\endcsname.\quad}
\makeatother
\section{Proofs of Bitwise Submask Lemmas}
\label{app:submask}

For completeness, we provide self-contained proofs of all bitwise submask lemmas invoked in Section~\ref{sec:tail}.
Throughout, $u \submask a$ means that every binary bit set in $u$ is set in $a$ ($u \bitand a = u$).
Recall from Section~\ref{sec:blockzero} the blockwise splitting criterion (\lean{submask\_block\_iff}, \lean{submask\_block\_mul\_add}): for $B < 2^r$,
\[
  u \submask (A \cdot 2^r + B)
  \iff \lfloor u / 2^r \rfloor \submask A \text{ and } (u \bmod 2^r) \submask B.
\]

\begin{lemma}[Elementary submask and modular properties; \lean{submask\_le}, \lean{eq\_zero\_of\_lt\_and\_submask\_two\_pow}, \lean{submask\_mul\_two\_pow\_add\_one\_mod}, \lean{sub\_mod\_two\_pow\_of\_dvd}, \lean{submask\_sub\_lowest\_bit}]
\label{lem:app-basic}
Let $u, a, y, M, c, p, q \in \N$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item If $u \submask a$, then $u \le a$.
  \item If $y < 2^p$ and $y \submask 2^p$, then $y = 0$.
  \item If $p \ge 1$ and $u \submask (c\cdot 2^p + 1)$, then $u \bmod 2^p \in \{0, 1\}$.
  \item If $2^p \mid M$, $2^p \le M$, and $0 < y < 2^p$, then $(M - y) \bmod 2^p = 2^p - y$.
  \item If $p < q$ and $2^q \mid M$, then $M + (2^q - 2^p) - 2^p \submask M + (2^q - 2^p)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Writing $u = \sum_i u_i 2^i$ and $a = \sum_i a_i 2^i$ in binary ($u_i, a_i \in \{0, 1\}$), every bit position $i$ with $u_i = 1$ also has $a_i = 1$, so $u = \sum_{u_i = 1} 2^i \le \sum_{a_i = 1} 2^i = a$.

(ii) The sole bit set in $2^p$ is bit~$p$, whereas every bit set in $y < 2^p$ has index $i < p$; thus $y$ has no set bits and $y = 0$.

(iii) Since $1 < 2^p$, blockwise splitting at $2^p$ gives $(u \bmod 2^p) \submask 1$, whence $u \bmod 2^p \le 1$ by~(i).

(iv) Write $M = c'\cdot 2^p$ with $c' \ge 1$. Then $M - y = (c' - 1)2^p + (2^p - y)$ with $0 < 2^p - y < 2^p$, so $(M - y) \bmod 2^p = 2^p - y$.

(v) Write $M = c'\cdot 2^q$. In binary, $2^q - 2^p = \sum_{i=p}^{q-1} 2^i$, and subtracting $2^p$ clears bit~$p$ to produce $2^q - 2^{p+1} = \sum_{i=p+1}^{q-1} 2^i \submask 2^q - 2^p$. Since both remainders lie in $[0, 2^q)$, blockwise splitting gives $c'\cdot 2^q + (2^q - 2^{p+1}) \submask c'\cdot 2^q + (2^q - 2^p)$.
\end{proof}

\begin{lemma}[Top-block submask gap; \lean{submask\_lt\_top\_block\_le}, \lean{submask\_second\_top\_block}]
\label{lem:app-top-block}
Let $u, \ell, n, B \in \N$ with $\ell \le n$ and $B < 2^\ell$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item If $u \submask (2^n - 2^\ell) + B$ and $u < 2^n - 2^\ell$, then $\ell < n$ and $u \le (2^n - 2\cdot 2^\ell) + B$.
  \item For sharpness, if $\ell < n$, then $(2^n - 2\cdot 2^\ell) + B \submask (2^n - 2^\ell) + B$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Since $0 \le u < 2^n - 2^\ell$, necessarily $2^\ell < 2^n$, i.e., $\ell < n$.
Write $2^n - 2^\ell = (2^{n-\ell} - 1)2^\ell$.
Blockwise splitting at $2^\ell$ yields $(u \bmod 2^\ell) \submask B$, so $u \bmod 2^\ell \le B$ by Lemma~\ref{lem:app-basic}(i).
Moreover $\lfloor u / 2^\ell \rfloor \le 2^{n-\ell} - 2$, since otherwise $u \ge (2^{n-\ell} - 1)2^\ell = 2^n - 2^\ell$.
Therefore
\[
  u = \lfloor u / 2^\ell \rfloor 2^\ell + (u \bmod 2^\ell)
  \le (2^{n-\ell} - 2)2^\ell + B = (2^n - 2\cdot 2^\ell) + B.
\]

(ii) Since $\ell < n$, we have $2^{n-\ell} \ge 2$ and $(2^{n-\ell} - 2) \submask (2^{n-\ell} - 1)$ (all bits $0, \dots, n - \ell - 1$ are set in $2^{n-\ell} - 1$).
Because $B < 2^\ell$ and $B \submask B$, blockwise splitting gives $(2^{n-\ell} - 2)2^\ell + B \submask (2^{n-\ell} - 1)2^\ell + B$.
\end{proof}

\begin{lemma}[Boundary submask test for Blocks $C - 1$ and $C - 2$; \lean{submask\_L\_C\_iff}, \lean{not\_submask\_L\_C\_succ}]
\label{lem:app-LC}
Let $r, j, k, d \in \N$ satisfy $r + 1 \le j$, $j + 2 \le k$, and $2^r \le d < 2^{r+1}$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item $(2^{j+1} - 2d) \submask (2^k - d)$ if and only if $d = 2^r$.
  \item If $2^r < d < 2^{r+1}$, then $(2^{j+1} - 2d + 1) \not\submask (2^k - d)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $d < 2^{r+1} \le 2^j$, write $2^k - d = (2^{k-j} - 1)2^j + (2^j - d)$ with $0 < 2^j - d < 2^j$.

For sufficiency in~(i), let $d = 2^r$.
Then $2^{j+1} - 2^{r+1} = 1\cdot 2^j + (2^j - 2^{r+1})$ with $0 \le 2^j - 2^{r+1} < 2^j$.
Since $k - j \ge 2$, we have $1 \submask (2^{k-j} - 1)$.
At the lower $2^j$-block, $2^j - 2^r = (2^{j-r-1} - 1)2^{r+1} + 2^r$ and $2^j - 2^{r+1} = (2^{j-r-1} - 1)2^{r+1} + 0$; since $0 \submask 2^r < 2^{r+1}$, blockwise splitting yields $(2^j - 2^{r+1}) \submask (2^j - 2^r)$, and hence $(2^{j+1} - 2^{r+1}) \submask (2^k - 2^r)$.

For necessity in~(i) and for~(ii) simultaneously, assume $2^r < d < 2^{r+1}$, let $\varepsilon \in \{0, 1\}$, and suppose for contradiction that $w_\varepsilon := 2^{j+1} - 2d + \varepsilon \submask (2^k - d)$.
Blockwise splitting at $2^j$ gives $(w_\varepsilon \bmod 2^j) \submask (2^j - d)$.
\begin{itemize}[leftmargin=2em]
  \item If $2d > 2^j$, then $2d \ge 2^j + 2$ (both sides are even as $j \ge 1$), so $0 < w_\varepsilon < 2^j$.
  Hence $w_\varepsilon = w_\varepsilon \bmod 2^j \le 2^j - d$ by Lemma~\ref{lem:app-basic}(i), giving $2^j + \varepsilon \le d$, contrary to $d < 2^{r+1} \le 2^j$.
  \item If $2d \le 2^j$, then $2^{r+1} < 2d \le 2^j$, so $r + 2 \le j$ and $4\cdot 2^r \le 2^j$.
  Since $2d - \varepsilon \ge 2^{r+1} + 1 > 0$, we have $w_\varepsilon = 1\cdot 2^j + (2^j - 2d + \varepsilon)$ with $0 \le 2^j - 2d + \varepsilon < 2^j$, whence $(2^j - 2d + \varepsilon) \submask (2^j - d)$.
  Now split at $2^{r+1}$: write $2^j - d = (2^{j-r-1} - 1)2^{r+1} + (2^{r+1} - d)$ and $2^j - 2d + \varepsilon = (2^{j-r-1} - 2)2^{r+1} + (4\cdot 2^r - 2d + \varepsilon)$.
  Because $2^r + 1 \le d \le 2^{r+1} - 1$, we have $2 + \varepsilon \le 4\cdot 2^r - 2d + \varepsilon \le 2^{r+1} - 2 + \varepsilon < 2^{r+1}$ and $0 < 2^{r+1} - d < 2^{r+1}$.
  Blockwise splitting and Lemma~\ref{lem:app-basic}(i) therefore force $4\cdot 2^r - 2d + \varepsilon \le 2^{r+1} - d$, i.e., $2^{r+1} + \varepsilon \le d$, contradicting $d < 2^{r+1}$. \qedhere
\end{itemize}
\end{proof}

\begin{lemma}[Phase~1 submask characterization; \lean{submask\_phase1\_iff}]
\label{lem:app-phase1}
Let $r, k, q, s \in \N$ satisfy $r + 2 \le k$, $1 \le q < 2^{r+1}$, and $0 \le s \le 2^{r+1} - q$.
Then
\[
  \bigl((2^k - 2^{r+1}) - s\bigr) \submask \bigl((2^k - 2^{r+1}) + q\bigr)
  \iff s = 0 \text{ or } s = 2^{r+1} - q.
\]
\end{lemma}

\begin{proof}
Set $R := 2^r$ so that $2R = 2^{r+1}$; since $r + 2 \le k$, we have $4R \le 2^k$, $2^k - 2R = (2^{k-r-1} - 1)\cdot 2R$, and $2^k - 4R = (2^{k-r-1} - 2)\cdot 2R$ with $2^{k-r-1} \ge 2$.

($\Leftarrow$) If $s = 0$, then $(2^k - 2R) = (2^{k-r-1} - 1)\cdot 2R + 0 \submask (2^{k-r-1} - 1)\cdot 2R + q$ since $0 \submask q < 2R$.
If $s = 2R - q$, then $(2^k - 2R) - (2R - q) = (2^{k-r-1} - 2)\cdot 2R + q \submask (2^{k-r-1} - 1)\cdot 2R + q$ since $(2^{k-r-1} - 2) \submask (2^{k-r-1} - 1)$ and $q \submask q < 2R$.

($\Rightarrow$) Suppose $(2^k - 2R - s) \submask (2^k - 2R + q)$ with $0 < s < 2R - q$.
Then $0 < s < 2R$, $2R \mid (2^k - 2R)$, and $2R \le 2^k - 2R$, so Lemma~\ref{lem:app-basic}(iv) (with $(M, y, p) = (2^k - 2R,\, s,\, r + 1)$) gives $(2^k - 2R - s) \bmod 2R = 2R - s$.
Blockwise splitting at $2R$ yields $(2R - s) \submask q$, whence $2R - s \le q$ by Lemma~\ref{lem:app-basic}(i), contradicting $s < 2R - q$.
\end{proof}

\needspace{8\baselineskip}
\begin{lemma}[Gap-jump submask characterizations; \lean{submask\_jump1\_iff}, \lean{submask\_jump2\_iff}, \lean{submask\_top\_2J\_iff}]
\label{lem:app-jumps}
Let $n, k, j, r, s, u, v \in \N$, and write $N = 2^n$, $K = 2^k$, $J = 2^j$, and $R = 2^r$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \textup{(Jump~1)} Suppose $r + 1 \le j$, $j + 2 \le k \le n$, and set $A := N - K + 2J - 2R$ and $t_1 := A + 1$.
  For every $u \in [t_1 - 2R,\, t_1 - 1]$,
  \[
    u \submask t_1 \iff u = t_1 - 1 \text{ or } u = t_1 - 2R.
  \]
  \item \textup{(Jump~2)} Suppose $j + 2 \le k \le n$, $N - K < u + K - 2J$ \textup{(}equivalently $u > N - 2K + 2J$ in $\Z$\textup{)}, and $u < N - K + 2J$.
  Then
  \[
    u \submask (N - K + 2J) \iff u = N - K.
  \]
  \item \textup{(Top-$2J$ block)} Suppose $s \le j$, $j + 2 \le n$, and $N - 4J + 2^s < v < N - 2J + 2^s$.
  Then
  \[
    v \submask (N - 2J + 2^s) \iff v = N - 2J.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Since $r + 1 \le j$ and $j + 2 \le k \le n$, we have $2R = 2^{r+1} \mid (N - K)$ and $2R \mid (2J - 2R)$, so $2R \mid A$; moreover $2J \ge 4R$, hence $A \ge 2J - 2R \ge 2R$.
\begin{itemize}[leftmargin=2em]
  \item ($\Rightarrow$) Suppose $u \submask (A + 1)$ with $A + 1 - 2R \le u \le A$, and assume for contradiction that $u \neq A$ and $u \neq A + 1 - 2R$.
  Then $y := A - u$ satisfies $0 < y \le 2R - 2 < 2R$.
  By Lemma~\ref{lem:app-basic}(iv) (with $(M, p) = (A,\, r + 1)$), $u \bmod 2R = (A - y) \bmod 2R = 2R - y \in [2, 2R - 1]$, contradicting Lemma~\ref{lem:app-basic}(iii) (with $(c, p) = (A / 2R,\, r + 1)$), which forces $u \bmod 2R \in \{0, 1\}$.
  \item ($\Leftarrow$) For $u = A$, put $q_0 := A / (2R) \in \N$ (as $2R \mid A$); writing $A = q_0 \cdot 2R + 0$ and $A + 1 = q_0 \cdot 2R + 1$ gives $A \submask (A + 1)$ since $0 \submask 1 < 2R$.
  For $u = A + 1 - 2R$, write $A = (N - K) + (2^{j+1} - 2^{r+1})$; since $2^{j+1} \mid (N - K)$ and $r + 1 < j + 1$, Lemma~\ref{lem:app-basic}(v) (with $(M, p, q) = (N - K,\, r + 1,\, j + 1)$) yields $(A - 2R) \submask A$.
  Because both $A - 2R$ and $A$ are even (as $2 \mid 2R$), adding $1$ sets only bit~$0$ on both sides, so $(A - 2R + 1) \submask (A + 1)$.
\end{itemize}

(ii) Since $2J < K \le N$, write $N - K + 2J = (2^{n-k} - 1)K + 2J$.
Clearly $N - K = (2^{n-k} - 1)K + 0 \submask (2^{n-k} - 1)K + 2J$.
Conversely, suppose $u \submask (N - K + 2J)$ and $u \neq N - K$.
If $u < N - K$, then Lemma~\ref{lem:app-top-block}(i) (with $(\ell, B) = (k,\, 2J)$) gives $k < n$ and $u \le (N - 2K) + 2J$, contradicting $N - K < u + K - 2J$.
If $N - K < u < N - K + 2J$, set $w := u - (N - K) \in (0, 2J)$.
Since $K \mid (N - K)$ and $w < 2J < K$, we have $u \bmod K = w$; blockwise splitting at $K$ gives $w \submask 2J = 2^{j+1}$, forcing $w = 0$ by Lemma~\ref{lem:app-basic}(ii) (with $(y, p) = (w,\, j + 1)$), a contradiction.

(iii) The argument is identical to~(ii), replacing $K$ by $2J = 2^{j+1}$ and $2J$ by $2^s$ (noting $2^s \le J < 2J$ and $4J \le N$).
Clearly $N - 2J \submask (N - 2J + 2^s)$.
If $v \submask (N - 2J + 2^s)$ with $v < N - 2J$, Lemma~\ref{lem:app-top-block}(i) (with $(\ell, B) = (j + 1,\, 2^s)$) yields $v \le N - 4J + 2^s$, contrary to hypothesis.
If $N - 2J < v < N - 2J + 2^s$, then $w := v - (N - 2J) = v \bmod 2J$ satisfies $0 < w < 2^s$ and $w \submask 2^s$ by blockwise splitting at $2J$, contradicting Lemma~\ref{lem:app-basic}(ii) (with $(y, p) = (w,\, s)$).
\end{proof}

\FloatBarrier
\section*{Declaration of competing interest}
The author declares that there are no known competing financial interests or personal relationships that could have appeared to influence the work reported in this paper.

\section*{Data and code availability}
The Lean~4 project described in Section~\ref{sec:formal}, its specification guide (\texttt{SPEC\_MAPPING.md}) and verification script (\texttt{verify.sh}) are archived at Zenodo (version~\texttt{v1.0.0}, DOI:~\href{https://doi.org/10.5281/zenodo.24985837}{\nolinkurl{10.5281/zenodo.24985837}}) and publicly available on GitHub at \href{https://github.com/gaoguanjie/poly-collatz-lean4}{\nolinkurl{https://github.com/gaoguanjie/poly-collatz-lean4}}.

\section*{Funding}
This research did not receive any specific grant from funding agencies in the public, commercial, or not-for-profit sectors.

\section*{Declaration of generative AI and AI-assisted technologies in the manuscript preparation process}
During preparation the author used Google Gemini to assist with Lean~4 formalization, verification scripts, consistency checks and \LaTeX{} editing. OpenAI Codex was used for mathematical and bibliographic review, numerical checks, Lean verification and revision of the manuscript. The author is responsible for the content of the article.

\needspace{23\baselineskip}
\bibliographystyle{elsarticle-num}
\bibliography{refs}

\end{document}